\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem,float}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdfauthor={Mingchang Liu},pdftitle={An additive-four bound for directed girth}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\numberwithin{equation}{section}

\setlist{itemsep=0.28em,topsep=0.4em}
\title{An additive-four bound for directed girth}
\author{Mingchang Liu}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that every finite loopless simple digraph on \(n\) vertices with minimum outdegree \(r\ge1\) has directed girth at most \(\lfloor n/r\rfloor+4\), improving Shen's bound of \(n/r+73\). The Caccetta--H\"aggkvist conjecture predicts \(\lceil n/r\rceil\). We count present and missing arcs between consecutive distance layers to bound the growth of forward balls. Exact computation verifies the resulting numerical inequalities.
\end{abstract}
\section{Introduction}
In a finite digraph on \(n\) vertices with minimum outdegree \(r>0\), how short a directed cycle must there be? Caccetta and H\"aggkvist \cite{CH} conjectured that every such digraph contains a directed cycle of length at most \(\lceil n/r\rceil\). This would be sharp. On the cyclic group of order \(n\), give each vertex arcs to the next \(r\) vertices, where \(1\le r<n\). The positive step sizes along a cycle sum to a multiple of \(n\), so the cycle needs at least \(\lceil n/r\rceil\) steps. Taking steps of size \(r\) until the remaining distance is at most \(r\), then taking that last step, gives a cycle of exactly this length.

The directed girth $g$ is the length of a shortest directed cycle. The conjecture holds for $r=2$ by Caccetta and H\"aggkvist \cite{CH}, for $r=3$ by Hamidoune \cite{Hamidoune}, and for $r=4,5$ by Ho\`ang and Reed \cite{HoangReed}. For unrestricted $r$, Chv\'atal and Szemer\'edi \cite{CS} proved that $g$ is at most \(n/r+2500\). Nishimura \cite{Nishimura} reduced the additive constant to 304, and Shen \cite{Shen} reduced it to 73. Shen \cite{Shen2000} also proved $g\le\max\{\lceil n/r\rceil,2r-2\}$, which gives the conjectured bound when $n\ge 2r^2-3r+1$. We obtain the following bound for all $n$ and $r$.
\begin{theorem}\label{thm:main}
Let \(D\) be a finite loopless simple digraph on \(n\) vertices with minimum outdegree \(r\ge1\). Its directed girth \(g(D)\) satisfies
\[
              g(D)\le \lfloor n/r\rfloor+4.
\]
\end{theorem}
The bound exceeds the conjectured value by three when \(r\nmid n\) and by four when \(r\mid n\). Opposite arcs are allowed, and the theorem imposes no indegree or connectivity condition.

After the first version of this paper appeared, Arendacz, Grzesik, Kuc and Sikora \cite{AGKS} obtained the stronger bound \(g\le n/r+5/2\). For girths from 5 to 68, Part~II of their proof uses the estimates for forward balls developed here.

We follow Chv\'atal and Szemer\'edi \cite{CS} in cutting down the graph and lifting a short cycle from an auxiliary digraph. Many arcs can have the same head, so a large minimum outdegree need not produce a large next distance layer. When the next layer is small, however, cutting the graph down to the ball costs each boundary vertex relatively few outneighbors. A boundary vertex with an outneighbor deep inside the ball can reach all of that neighbor's outneighbors in two steps. We replace these two-edge paths by single edges. Each shortcut drops several levels toward the root, while each ordinary edge rises at most one level. A cycle can therefore use few shortcuts. For the remaining vertices, we can discard those that lose too many outneighbors and give extra weight to a narrow strip along the boundary. If the total weight stays small, a girth bound in the repaired graph supplies a cycle short enough to lift.

This gives two ways to count the arcs between the boundary and the next layer. Unless enough arcs are present, the cut can be repaired using just the boundary strip. To count missing arcs, fix a vertex $v$ of the next layer that has a short path back into the ball. Boundary vertices that point to $v$ can share this return path. In the expanded walk, mark each arrival at $v$ along one of these shortcuts. If there is more than one mark, the segment from one mark to the next is already closed and uses the designated return just once. Unless many boundary vertices have no arc to $v$, this repair either gives a short cycle or leads from $v$ to a boundary vertex that sends arcs to nearly the entire next layer. Few vertices $v$ can have such returns, since the returns and the arcs back to the layer would otherwise form a short closed walk. Lower bounds for both present and missing arcs can now force the ball to grow.

\paragraph{How the two parts fit together.}
Write $t=n/r$. For $G\ge2$, let $T_G$ be the infimum of $n/r$ over finite loopless simple digraphs of girth at least $G$ and minimum outdegree $r\ge1$. This infimum is nondecreasing in $G$, since the class of admissible digraphs shrinks. It suffices to prove $T_{k+4}\ge k$ for each positive integer $k$. Indeed, take $k=\lfloor t\rfloor+1$. Since $t<k$, the girth must be at most $k+3=\lfloor t\rfloor+4$.

We denote the inequality $T_{k+4}\ge k$ by $E(k)$. The initial estimates in Section~\ref{sec:balls} and the forward-ball bounds in Section~\ref{sec:lower} and Appendix~\ref{sec:arithmetic} establish $E(k)$ through $k=175$. The induction starts with the harmonic girth inequality of Aharoni, Berger, Chudnovsky, Guo and Zerbib \cite{ABCGZ}. Each numerical test takes a proposed bound and asks whether the proof excludes an entire rectangle of possible sizes for two intermediate balls. The calculation makes 73,100 such tests.

For the remaining integers, suppose $L\ge176$ is the first for which $E(L)$ fails. The preceding case bounds the degree inside every vertex set of a counterexample. Section~\ref{sec:upper} uses this to construct a repair or force more incidences between two layers than those layers can have. Before applying an earlier case to a repaired graph, we show that its ratio is strictly less than $L-1$. The number 175 is where the two proofs meet. For $t\ge175$, one estimate handles the cuts far from the critical layer sizes. Appendix~\ref{sec:policy} covers the remaining sizes by four regions and proves a strict margin on each.

\section{Distance layers and positive weights}\label{sec:balls}
Write \(N^+(v)\) for the outneighbors of \(v\). The positive forward ball \(B_j^+(v)\) consists of vertices distinct from \(v\) reachable in at most \(j\) edges, and \(B_0^+(v)=\varnothing\). The closed ball also contains \(v\). The \(j\)-th layer consists of the vertices at distance exactly \(j\). A closed directed walk of positive length contains a directed cycle no longer than the walk.

\begin{lemma}\label{lem:complement}
Let \(j+k<G\) and suppose \(g(D)\ge G\). If \(|B_j^+(v)|\ge r p_j\) and \(|B_k^+(v)|\ge r p_k\) for every \(v\), then \(n-1\ge r(p_j+p_k)\). Moreover there is a vertex \(o\) for which \(|B_j^+(o)|+|B_k^+(o)|\le n-1\).
\end{lemma}
\begin{proof}
The forward \(j\)-ball and the backward \(k\)-ball at \(v\) are disjoint because an intersection gives a closed walk of length at most \(j+k\). Sum their sizes over \(v\). The backward term counts the same ordered pairs as the sum of the forward \(k\)-ball sizes, with the order reversed. The two assertions follow by averaging.
\end{proof}

For positive vertex weights \(w_v\), the outgoing head weight at \(v\) is \(d_w^+(v)=\sum_{u\in N^+(v)}w_u\). The following observation lets us work with head weights in a graph obtained by cutting a ball.
\begin{lemma}\label{lem:twins}
Let \(H\) be a finite loopless simple digraph with positive vertex weights \(w_v\) and positive minimum outgoing head weight. If its girth is at least \(G\), then
\[
                \frac{\sum_v w_v}{\min_v d_w^+(v)}\ \ge\ T_G .
\]
Moreover, on any such graph,
\begin{equation}\label{eq:harmonic}
                \sum_v\frac{w_v}{d_w^+(v)}\ \ge\ \frac{g(H)}2 .
\end{equation}
\end{lemma}
\begin{proof}
For rational weights choose a common multiple \(m\) such that each \(mw_v\) is an integer. Replace \(v\) by \(mw_v\) independent copies and each original arc by all arcs between the corresponding classes in its direction. Every cycle projects to a positive closed walk, and every original cycle lifts without changing length. The new digraph has \(m\sum_v w_v\) vertices, and every copy of \(v\) has outdegree \(m d_w^+(v)\). This gives the first assertion. For the second, Aharoni, Berger, Chudnovsky, Guo and Zerbib \cite[Theorem~1.3]{ABCGZ} proved \(g(H)\le2\sum_v 1/(d^+(v)+1)\) for digraphs of positive outdegree. In the graph of copies, the sum is \(\sum_v mw_v/(m d_w^+(v)+1)\). Let \(m\) tend to infinity through multiples of the common denominator. Approximation by positive rational weights proves both assertions for real weights.
\end{proof}
In particular \(T_G\ge G/2\). For \(G\ge3\), a graph of girth at least \(G\) has at most \(\binom n2\) arcs, so \(T_G\ge2\). These bounds supply all initial values used through \(G=8\).

\begin{lemma}[Removing the root term]\label{lem:root-atom}
Under a uniform $m$-fold replacement by independent copies, the ratio and girth are unchanged. At radii below the girth, the positive layer sizes divided by the minimum outdegree are unchanged. A normalized closed-ball size exceeds the corresponding positive-ball size by $1/(mr)$.
\end{lemma}
\begin{proof}
Every path between classes projects to a walk in the original graph, and a path reaching a different vertex can end at any copy of that vertex. A positive walk of length less than the girth cannot return to the root's class. The positive ball therefore contains full classes and the closed ball additionally contains just the chosen root. All the assertions follow.
\end{proof}
In particular, any strict limiting exclusion whose only error is the closed root holds at a sufficiently large finite copy number.

\section{Repairing a cut and charging one return}\label{sec:repair}

We bound both the weighted order of the cut and the length of the original walk obtained from an auxiliary cycle. Lemmas~\ref{lem:strip} and~\ref{lem:gate} give these bounds, respectively.  Cutting off the
outer layers preserves every outgoing neighborhood well inside the ball,
but can leave its last one or two layers deficient.  A deficient vertex
with a sufficiently deep neighbor can recover a full neighborhood by
replacing a two-edge path with one auxiliary edge.  The remaining
deficiencies are repaired by increasing the weights in a short strip.
The depth lost by each replacement limits how often it can occur on a
cycle.  When a return through an exterior vertex is also used, that return
is charged only once, regardless of how many auxiliary edges use it.

\paragraph{A first example.}
Suppose the minimum outdegree is eight. If a frontier vertex keeps six heads after a cut and all six lie in the outer strip, giving those heads weight $4/3$ restores outgoing head weight eight. A vertex with a sufficiently deep retained head can instead borrow that head's eight original outneighbors. For strip width three, each borrowed edge falls at least two levels. A nine-edge auxiliary cycle can use at most three such edges, since each other edge rises at most one level. Figure~\ref{fig:paths} shows this replacement and its version with a common exterior vertex.

\subsection{The cut and its preliminary repair}

Let $D$ have minimum outdegree at least $r>0$, let $o$ be a root, and
write $B_i$ for its closed forward ball and $S_i=B_i\setminus B_{i-1}$
for its $i$th distance layer, with $B_0=\{o\}$.  The level of a vertex
is its distance from $o$.  Every original edge increases the level by
at most one.  We cut at radius $d\ge1$ and put
\[
 P=S_d,\qquad Q=S_{d+1},\qquad V=\frac{|B_d|}{w},
 \qquad \phi=\frac r w,
\]
where $w>0$ is a normalization unit.  Keeping $w$ arbitrary will allow
the same construction to be used with $w=r$ in the bounded range and
with $w=r/(1+3/t)$ in the large-ratio argument.  All masses in this
section are vertex counts divided by $w$. Outgoing degree is still
measured in vertices.

For $a\in P$, its \emph{exposure} is
\[
 x(a)=\frac{|N_D^+(a)\cap Q|}{w}.
\]
Fix a threshold $\lambda\ge0$.  A frontier vertex is \emph{low} if
$x(a)\le\lambda$ and \emph{high} otherwise.  There are two deletion
constructions.

In the construction without a gate, delete every high vertex of $P$.
In the construction with a gate, fix $v\in Q$, call $a\in P$
\emph{covered} if $a\to v$, and delete precisely the high vertices
that are not covered.  Let $Z$ be the deleted set and put
\begin{equation}\label{eq:repair-loss}
 \eta=\frac{|Z|}{w},\qquad \delta=\lambda+\eta<\phi.
\end{equation}
The root is retained, since $Z\subseteq S_d$ and $d\ge1$.

For the gate construction, suppose that a directed path from $v$ ends
at a vertex $a_v$ which is either in $B_{d-1}$ or is a low vertex of
$P$.  Write its length as $\ell$ and set
\begin{equation}\label{eq:charged-return}
 J=\ell+1.
\end{equation}
The extra one pays for an edge leaving the terminal $a_v$. The edge
entering $v$ will be a baseline edge of the auxiliary cycle.  The
terminal survives deletion.  From each covered vertex $a\in P$, add
edges to every surviving original outneighbor $b$ of $a_v$ in $B_d$.
Represent such an edge by the original walk
\begin{equation}\label{eq:gate-representative}
 a\longrightarrow v\longrightarrow\cdots\longrightarrow a_v
       \longrightarrow b,
\end{equation}
of length $1+J$.  All these representatives use the same gate and the
same return path.  If $a_v$ is itself covered, its edge to $v$ already
closes an original walk of length $J$. Applications may stop at that
point.  In the construction without a gate there are no such edges,
and we put $J=0$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  >=Stealth,
  pt/.style={circle,draw,fill=white,inner sep=1.2pt,minimum size=6mm},
  ghost/.style={circle,draw=black!35,fill=white,minimum size=6mm},
  arr/.style={->,semithick},
  aux/.style={->,dashed,semithick},
  ret/.style={->,densely dotted,thick},
  lost/.style={->,semithick,black!40},
  guide/.style={black!25,thin},
  cut/.style={black!55,dashed},
  every node/.style={font=\small}]
\begin{scope}
  \node[font=\small\bfseries] at (2.85,3.25) {(a) Strip-repair shortcut};
  \fill[black!7] (1.30,-.45) rectangle (4.75,2.25);
  \node[font=\footnotesize,text=black!70] at (3.025,2.02) {strip ($s$ layers)};
  \foreach \xx/\lab in {.45/{S_{d-s}},1.95/{S_{d-s+1}},4.15/{S_d}} {
    \draw[guide] (\xx,-.45)--(\xx,2.25);
    \node at (\xx,2.55) {$\lab$};
  }
  \node at (3.05,2.55) {$\cdots$};
  \node[text=black!50] at (5.40,2.55) {$S_{d+1}$};
  \draw[cut] (4.75,-.45)--(4.75,2.75);
  \node[pt] (u) at (.45,1.0) {$u$};
  \node[pt] (z) at (1.95,1.0) {$z$};
  \node[pt] (x) at (4.15,1.0) {$x$};
  \node[ghost] (y) at (5.40,1.0) {};
  \draw[lost] (x)--(y);
  \draw[arr] (x) to[out=150,in=30] (u);
  \draw[arr] (u)--(z);
  \draw[aux] (x) to[bend left=30]
    node[below=2pt] {drop $\ge s-1$} (z);
  \draw[->,thin,black!60] (.15,-.80)--(5.75,-.80);
  \node[below] at (2.95,-.80) {level (distance from $o$)};
\end{scope}
\begin{scope}[xshift=6.75cm]
  \node[font=\small\bfseries] at (3.25,3.25) {(b) Shared exterior gate};
  \fill[black!7] (0,-.45) rectangle (4.55,2.25);
  \draw[guide] (2.95,-.45)--(2.95,2.25);
  \draw[cut] (4.55,-.45)--(4.55,2.75);
  \node at (1.475,2.55) {$B_{d-1}$};
  \node at (3.75,2.55) {$P=S_d$};
  \node at (5.60,2.55) {$Q=S_{d+1}$};
  \node[font=\footnotesize,text=black!70] at (.40,2.02) {$B_d$};
  \node[pt] (a)  at (3.75,1.45) {$a$};
  \node[pt] (ap) at (3.75,.35) {$a'$};
  \node[pt] (v)  at (5.60,.90) {$v$};
  \node[pt] (av) at (.70,.20) {$a_v$};
  \node[pt] (b)  at (1.90,1.30) {$b$};
  \draw[arr] (a)--(v);
  \draw[arr] (ap)--(v);
  \draw[ret] (v) .. controls (5.85,-1.25) and (.55,-1.25) .. (av);
  \node[font=\footnotesize] at (3.10,-1.18) {return path from $v$: $\ell$ edges};
  \draw[arr] (av)-- node[left=1pt,pos=.45,font=\footnotesize] {$+1$} (b);
  \draw[aux] (a) to[bend right=12] (b);
  \draw[aux] (ap) to[bend left=12] (b);
\end{scope}
\end{tikzpicture}
\caption{Solid arrows are original arcs and dashed arrows are auxiliary edges.
(a) After the cut, $x$ loses the gray arc. Its retained neighbor $u$ is at
level at most $d-s$, so replacing $x\to u\to z$ by $x\to z$ drops at least
$s-1$ levels. The shaded strip receives the extra weight.
(b) Both $a$ and $a'$ reach $b$ through the same gate $v$ and the same
dotted return path. The entry into $v$ counts as one edge. The remaining
$J=\ell+1$ edges are charged once in Lemma~\ref{lem:gate}. The terminal
$a_v$ is shown inside $B_{d-1}$ and can also be a low vertex of $P$.}
\label{fig:paths}
\end{figure}

Let $F_0$ consist of the surviving original edges in $B_d\setminus Z$
and these gate edges, when present.  It has minimum outdegree at least
\begin{equation}\label{eq:preliminary-degree}
 r-(\lambda+\eta)w=(\phi-\delta)w.
\end{equation}
Indeed, an uncovered surviving frontier vertex is low and loses at
most $(\lambda+\eta)w$ original heads.  A covered vertex receives the
surviving heads of $a_v$. There are at least $r-(\lambda+\eta)w$ if
$a_v$ is low, and at least $r-\eta w$ if $a_v$ is deeper.  A vertex
before the frontier loses at most $\eta w$ heads.  Moreover, a vertex
at level at most $d-2$ loses none of its original heads.  Thus only
levels $d-1$ and $d$ can be deficient, where \emph{deficient} means
having fewer than $r$ distinct heads in $F_0$.

Throughout the construction, coincident edges are kept only once, with
one chosen representative.  In particular, degree counts are counts
of distinct heads.  Prefer an original representative when available.
A gate edge from a vertex to itself gives the original closed walk
\eqref{eq:gate-representative} immediately.  Such loops will be handled
before an auxiliary girth theorem is applied.

\subsection{The weight paid for the boundary strip}

Without deletions only the last layer can lose outneighbors. Deleting boundary vertices can also leave the preceding layer deficient, so the second construction needs one more layer in its strip. In both constructions $M$ bounds the mass of the strip before deletion. We call this bound the strip stock.
\begin{lemma}[Strip repair]\label{lem:strip}
There are two forms of the repair.

\emph{(i) A cut without deletion.}
Suppose that only vertices of $S_d$ can have fewer than $r$ heads in
$D[B_d]$, and that every vertex retains at least $(\phi-e)w$ heads,
where $0\le e<\phi$.  If $2\le s\le d$, use the strip
\[
 S_{d-s+1}\cup\cdots\cup S_d.
\]
If its mass is at most $M$, there is an auxiliary weighted graph with
outgoing head-weight at least $r$ at every vertex and total weight $W$
satisfying
\begin{equation}\label{eq:repair-no-deletion}
 \frac Wr\le \frac V\phi+
                 \frac{Me}{\phi(\phi-e)}.
\end{equation}
Every nonoriginal edge has a two-edge original representative and
drops at least $s-1$ levels.

\emph{(ii) A cut with deletion, with or without a gate.}
For the preliminary graph above, let $2\le s<d$ and use the strip
\[
 S_{d-s}\cup\cdots\cup S_d.
\]
If its mass before deletion is at most $M$, there is an auxiliary
weighted graph with outgoing head-weight at least $r$ at every vertex
and
\begin{equation}\label{eq:repair-weight}
 \frac Wr
 \le \frac1\phi\left(V-\eta+
                      (M-\eta)\frac\delta{\phi-\delta}\right)
 =\frac V\phi+
   \frac{(M-\phi)\delta+\phi\lambda}{\phi(\phi-\delta)}.
\end{equation}
Each new strip-repair edge is represented by one edge of $F_0$
followed by one original edge, and drops at least $s-1$ levels.
All other edges increase the level by at most one.

A second choice in either case is to give every retained vertex the enlarged weight without adding strip-repair edges.  The same
respective bound holds with $M=V$.  This option includes the root and
is available at every cut depth.
\end{lemma}

\begin{proof}
For (i), consider a deficient frontier vertex having a retained head
$u$ at level at most $d-s$.  Add edges from that vertex to all the
original outneighbors of $u$.  These neighbors have level at most
$d-s+1\le d-1$, so all survive the cut, and the augmented vertex now
has at least $r$ heads.  Each new edge drops at least $s-1$ levels.
A deficient vertex for which this is impossible has all its retained
heads in the displayed $s$-layer strip.  Give vertices in that strip
weight $\phi/(\phi-e)$ and every other vertex weight one.  The latter
deficient vertices then have outgoing head-weight at least
$(\phi-e)w\cdot\phi/(\phi-e)=r$. Every other vertex has at least
$r$ heads of weight at least one.  The extra total weight is at most
$Mw\,e/(\phi-e)$, proving \eqref{eq:repair-no-deletion}.

For (ii), a deficient vertex is at level $d-1$ or $d$.  If it has an
$F_0$-head $u$ at level at most $d-s-1$, add edges through $u$ to all
its original outneighbors.  These heads lie at levels at most
$d-s\le d-2$, hence are undeleted, and again there are at least $r$
of them.  The new edge drops at least $s-1$ levels even when its tail
is at level $d-1$.  Its first constituent may be a gate edge. Its
second constituent is always original.  A deficient vertex not
augmented this way has all its $F_0$-heads in levels $d-s,\ldots,d$.
Give this strip weight $\phi/(\phi-\delta)$ and all other vertices
weight one.  Equation~\eqref{eq:preliminary-degree} now gives outgoing
head-weight at least $r$ everywhere.

Every deleted vertex lies in the strip.  Its surviving mass is
therefore at most $M-\eta$, while the retained graph has mass
$V-\eta$.  Adding the extra weight gives the first expression in
\eqref{eq:repair-weight}. The equality follows from
$\eta=\delta-\lambda$.  Original edges rise at most one level, and
gate edges start on $S_d$ and end in $B_d$, so they do not rise.
If an added strip edge coincides with an earlier edge, keep the earlier
representative. This preserves the required head set, and the
level-drop assertion remains true for every edge still designated as
a strip-repair edge.

Finally, for the whole-ball option the preliminary degree floors hold
everywhere.  Multiplying all retained vertex weights by
$\phi/(\phi-e)$ in (i), or by $\phi/(\phi-\delta)$ in (ii), proves
the assertion directly, without adding any further edges.
\end{proof}

In (i) the strip mass is the mass of $B_d\setminus B_{d-s}$.
In (ii) it is the mass of $B_d\setminus B_{d-s-1}$.  Consequently,
if $b_i$ is an already proved lower bound for $|B_i|/w$, one may use
\begin{equation}\label{eq:repair-stocks}
 M=V-b_{d-s}\quad\hbox{in (i)},\qquad
 M=V-b_{d-s-1}\quad\hbox{in (ii)}.
\end{equation}
The same formulas are conservative when $b_i$ is only a lower bound
for the corresponding positive ball.  In particular, the convention
$b_0=0$ may overcount the root in the stock, which is harmless.
At small depths use the whole-ball option instead of assigning
nonexistent layers a positive-ball interpretation. Use this option in (i) when $d<s$, and for (ii) when $d\le s$.  Its stock is $V$,
including the root.

\subsection{The integer length bound}

\begin{lemma}[One charged gate return]\label{lem:gate}
Let $F$ be either auxiliary graph of Lemma~\ref{lem:strip}, with a
representative fixed for every edge.  If $F$ has a directed closed
walk of positive integer length $L$, then $D$ has a positive closed
walk of length at most
\begin{equation}\label{eq:integer-lift}
 L+\left\lfloor\frac Ls\right\rfloor+J.
\end{equation}
Here $J$ is given by \eqref{eq:charged-return} in the gate construction
and is zero otherwise.  In the whole-ball option the sharper bound
is $L+J$, since no strip-repair edges are present.
\end{lemma}

\begin{proof}
Let $A$ be the number of occurrences of strip-repair representatives
on the auxiliary walk, counting multiplicity.  Each of them drops
at least $s-1$ levels. Each of the other $L-A$ edges rises by at most
one.  The total level change of a closed walk is zero, so
\[
 0\le (L-A)-(s-1)A=L-sA.
\]
Both $A$ and $L$ are integers.  Thus
\begin{equation}\label{eq:integer-repair-count}
 A\le\left\lfloor\frac Ls\right\rfloor.
\end{equation}

Expand each edge using its fixed representative.  An ordinary
representative contributes one original edge.  A gate representative
contributes its first edge into $v$, followed by the return suffix
of length $J$.  A strip-repair representative contributes one of
these two representatives and then one additional original edge.
Thus there are $L$ baseline original edges, $A$ additional original
edges, and one suffix of length $J$ for each use of a gate
representative.  This accounting includes a gate representative
that is the first constituent of a strip repair.

If there is no gate use, the expanded walk has length $L+A$.
Otherwise mark each deliberate arrival at $v$ along the first edge
of a gate representative.  If there is one mark, view the entire
expanded closed walk as starting there.  If there is more than one,
keep the interval from one mark to the next in cyclic order.
The resulting positive closed original walk has exactly one
designated return suffix and at most the original $L+A$ other
edges.  Incidental visits to $v$ along the chosen paths need not be
marked and do not affect this upper bound.  Its length is therefore
at most $L+A+J$, proving \eqref{eq:integer-lift} by
\eqref{eq:integer-repair-count}.

The integer floor is taken using the original auxiliary length $L$.
The interval retained between gate marks need not itself be an
auxiliary closed walk, so no new level count is asserted for that
interval.  Shortening only discards some of the already counted
baseline and additional edges.  Finally, any positive original
closed walk contains a directed cycle of no greater length.  These
two shortenings therefore preserve the stated integer bound.
\end{proof}

Any upper bound for the charged return may replace $J$ on the right
of \eqref{eq:integer-lift}.  In particular, the large-ratio argument
uses a normalized real upper bound for $J/t$ and the weaker expression
$(1+1/s)L+J$. The bounded-range argument keeps the integer floor.

\subsection{Applying a previously proved girth bound}

The weight bound is established before any girth estimate is applied
to the auxiliary graph.  Lemma~\ref{lem:twins} transfers an available
order-to-minimum-degree bound to its positive vertex weights. In particular, if
$A_h\le T_h$ has already been proved and $W/r<A_h$, the weighted
auxiliary has a cycle of length less than $h$.  This uses an available
bound at horizon $h$, not the conclusion sought for the original
graph.  Rational weights give an exact independent-twin realization.
For real weights, a strict inequality $W/r<A_h$ persists under a
sufficiently close rational approximation from above on the same
finite support.  The latter preserves every outgoing head-weight
lower bound.

\begin{proposition}[The auxiliary horizon]\label{prop:repair-anchor}
Suppose the original graph has girth at least the integer $G$.  For
an integer return charge $J\ge0$, put
\begin{equation}\label{eq:repair-horizon}
 h_s(J)=1+\max\left\{1\le L<G:
       L+\left\lfloor\frac Ls\right\rfloor+J<G\right\},
\end{equation}
whenever the set is nonempty.  For the whole-ball option one may
take $s=G+1$ in this formula.  Let $A_{h_s(J)}\le T_{h_s(J)}$ be
a previously proved lower bound, which we call an anchor. If the corresponding upper bound for
$W/r$ in Lemma~\ref{lem:strip} is strictly below $A_{h_s(J)}$,
the proposed cut and return configuration is impossible.
\end{proposition}

\begin{proof}
The function $L\mapsto L+\lfloor L/s\rfloor+J$ is increasing on
the positive integers.  Thus all lengths below $h_s(J)$ satisfy the
strict length test in \eqref{eq:repair-horizon}.  In particular, a
loop formed by a gate edge already gives a forbidden original walk, since
$1+J<G$.  If no such loop occurs, the auxiliary is simple and
loopless and has positive outgoing head-weight.  Apply the weighted
transfer to obtain a cycle of length $L<h_s(J)$.  Lemma~\ref{lem:gate}
then gives an original cycle of length less than $G$, a contradiction.
For the whole-ball option, $L<G<s$ implies $\lfloor L/s\rfloor=0$,
so the same formula encodes its sharper lift.  If the set in
\eqref{eq:repair-horizon} is empty, it supplies no test.
\end{proof}

Here is the form used for exposure tails and missed frontier mass.
Take $w=r$, so $\phi=1$, let $\overline V$ be an upper bound for the
closed cut mass, and let $M>1$ be an upper bound for the relevant
strip stock.  For the selected anchor write
\[
 K=A_{h_s(J)}-\overline V>0.
\]
Equations~\eqref{eq:repair-weight} and
\eqref{eq:repair-horizon} exclude a configuration whenever
\begin{equation}\label{eq:repair-allowance}
 \eta<\frac{K-(K+M)\lambda}{K+M-1},
 \qquad K-(K+M)\lambda>0.
\end{equation}
Indeed, this inequality implies $\lambda+\eta<1$, and it is
equivalent to
\[
 \overline V+
 \frac{(M-1)(\lambda+\eta)+\lambda}{1-\lambda-\eta}
       < A_{h_s(J)}.
\]
In the no-gate case, deleting all vertices with exposure greater
than $\lambda$ is always available.  Their mass $H(\lambda)$ must
therefore satisfy
\begin{equation}\label{eq:repair-tail}
 H(\lambda)\ge
       \frac{\bigl[K-(K+M)\lambda\bigr]_+}{K+M-1},
 \qquad [x]_+=\max\{x,0\}.
\end{equation}
For the gate construction at threshold zero, the corresponding
allowance for missed positive-exposure mass is
$K/(K+M-1)$, provided a return of charge at most $J$ reaches an
acceptable terminal.  Equality alone is not excluded in either
statement. Later incidence arguments use a strict reverse
inequality to obtain the contradiction.

The cuts use closed balls. By Lemma~\ref{lem:root-atom}, a sufficiently large finite blowup lets us apply every strict exclusion above to positive-ball bounds. In the whole-ball option, the strip mass includes the root before we take this limit.

\section{A finite induction on the girth}\label{sec:lower}

The lower range is proved by bounding forward balls at every root.  The
ordinary growth estimate loses strength when several consecutive layers
have nearly the same size.  In that situation we use two adjacent cuts.
The inner cut forces many incidences from its frontier into the next
layer.  Short returns from that layer force many of the complementary,
missing incidences.  If the two requirements exceed the size of the
frontier, the proposed ball sizes are impossible.

Only two real variables, the masses of the two intermediate balls, are
needed at each step.  We enclose all their possible values in one
rectangle and apply the same inequalities throughout that rectangle.
There is no subdivision of this rectangle.  The estimates below, followed
by a completely specified rational recurrence, prove
\begin{equation}\label{eq:lower-result}
 T_G\ge G-4\quad(9\le G\le179),
 \qquad T_{179}\ge175.717782.
\end{equation}
The initial bounds through girth eight and the complementary-ball averaging argument are given in Section~\ref{sec:balls}.

\subsection{Growth estimates for a forward ball}

Let $D$ have minimum outdegree $r\ge1$ and girth at least $G$. Fix an established bound $1<\tau\le T_G$.  All masses in this
section are divided by the original minimum outdegree $r$.  Write
$b_j=|B_j^+(v)|/r$ for the positive forward-ball mass about a fixed
root, put $S_j=B_j^+(v)\setminus B_{j-1}^+(v)$ for $j\ge1$, and set
\[
 F=G/2,\qquad \rho=1-1/\tau.
\]
Let $A$ be a nonempty set of vertices already reached, of mass $a$.
Some vertex of $A$ sends mass at most $a/\tau$ into $A$, since
otherwise $D[A]$ would have order-to-minimum-outdegree ratio less
than $\tau$. Suppose each vertex of $A$ sends mass at least $\beta$
into the region being explored. The chosen vertex then sends mass
at least $\beta-a/\tau$ outside $A$ in that region. After one more
step the reached set includes $A$ and these new vertices, so its
mass is at least
\begin{equation}\label{eq:lower-set-growth}
 \rho a+\beta.
\end{equation}
Applied to a closed ball, this gives, after removing the root atom by
the twin limit,
\begin{equation}\label{eq:lower-ordinary}
 b_{j+1}\ge 1+\rho b_j.
\end{equation}

The harmonic inequality of \cite{ABCGZ}, in the form stated in
Section~\ref{sec:balls}, gives a second estimate.  Let
$q=b_{j+1}-b_j<1$.  In the induced closed $j$-ball, all vertices before
the last layer retain outgoing mass at least one, and vertices of its
last layer retain at least $1-q$.  Its reciprocal-degree sum is
therefore at most
\[
 b_{j-1}+\frac{b_j-b_{j-1}}{1-q}
\]
in the twin limit.  This sum is at least $F$, so, when $b_j<F$,
\begin{equation}\label{eq:lower-harmonic-growth}
 b_{j+1}\ge b_j+\frac{F-b_j}{F-b_{j-1}}.
\end{equation}
If $q\ge1$, the same conclusion follows from $b_{j-1}\le b_j<F$.
For ordered lower bounds $0\le x\le y\le F-1$, both partial
derivatives of
$y+(F-y)/(F-x)$ are nonnegative.  Capping this expression at $F-1$
makes it a valid lower estimate even if the actual $b_j$ exceeds $F-1$.
This explains the cap in the recurrence below. It is not an additional
restriction on a ball.

We shall also use the sharper strip available when no vertices are
deleted.  For $s\ge2$ and an integer return charge $0\le J\le G-1$, the horizon in Proposition~\ref{prop:repair-anchor} has the following closed form, extended to include length zero:
\begin{equation}\label{eq:lower-horizon}
 h_s(J)=1+R-\left\lfloor\frac{R+1}{s+1}\right\rfloor,
 \qquad R=G-1-J.
\end{equation}
Thus $h_s(J)-1$ is the largest nonnegative integer $L$ satisfying
$L+\lfloor L/s\rfloor+J<G$.  To verify the formula, write
$R=a(s+1)+b$, $0\le b\le s$.  The largest $L$ is $as+b$ if
$b<s$, and $as+s-1$ if $b=s$.  Use an already established anchor
$A_h\le T_h$ when $3\le h<G$, use only the current input $\tau$
when $h=G$, and use zero when $h<3$. Write $A_{s,J}$ for this value.
If only $L=0$ is admissible, then $h_s(J)=1$ and the test supplies no bound.

\begin{lemma}[A strip with no deletions]\label{lem:lower-sharp-strip}
If $2\le s\le j$, $A=A_{s,0}$, and $b_j<A$, then
\begin{equation}\label{eq:lower-sharp-strip}
 b_{j+1}\ge b_j+\frac{A-b_j}{A-b_{j-s}}.
\end{equation}
For lower inputs $u\le v\le A-1$, the safe monotone update is
$\min\{A-1,v+(A-v)/(A-u)\}$.
\end{lemma}
\begin{proof}
Put $q=b_{j+1}-b_j$.  The case $q\ge1$ is immediate.  Otherwise cut
after level $j$.  Only the last layer can lose heads.  A deficient vertex
having a retained head at level at most $j-s$ is repaired through that
head, as in Section~\ref{sec:repair}. All the head's original
outneighbors remain in the cut.  Every other deficient vertex has all
retained heads in the last $s$ layers.  Give these layers weight
$1/(1-q)$ and all earlier vertices weight one.  The weighted outgoing
mass is at least one, and the total weighted mass is at most
\[
 b_j+(b_j-b_{j-s})\frac{q}{1-q}.
\]
The root atom disappears in the twin limit.  Every added arc drops at
least $s-1$ levels, so a cycle of length $L$ uses at most
$\lfloor L/s\rfloor$ such arcs.  Expansion would contradict girth $G$
if the displayed weighted mass were smaller than $A$.  Rearranging its
lower bound $A$ proves \eqref{eq:lower-sharp-strip}.  The partial
derivatives of $v+(A-v)/(A-u)$ are
$(A-v)/(A-u)^2$ and $1-1/(A-u)$. Both are nonnegative on the stated
domain.  If $b_j>A-1$, the inclusion of successive balls gives $b_{j+1}\ge b_j>A-1$.
\end{proof}

The distinction between this strip and a deletion strip matters.  With
no deletions only the final layer can be deficient, and $s$ layers are
weighted.  Deleting frontier vertices may also make the preceding
layer deficient. The repair of Section~\ref{sec:repair} then weights
$s+1$ layers.

\subsection{Two consecutive cuts}

Suppose that universal positive-ball lower bounds
$p_0,\ldots,p_{d+1}$ have already been proved, where $d\ge3$.  To
prove the next bound $z<\tau$, suppose that $b_{d+2}<z$.  Write
\[
 V=b_d,\quad Y=b_{d+1},\quad
 P=S_d,\quad Q=S_{d+1},\quad U=S_{d+2}.
\]
The frontier of the inner cut is $P$, and the possible gates are the vertices in $Q$. Under the assumption $b_{d+2}<z$, the one-step growth estimates constrain $V$ and $Y$. Appendix~\ref{sec:arithmetic} computes bounds by bisection. For now suppose that
\begin{equation}\label{eq:lower-enclosure}
 v_-\le V\le v_+,\qquad y_-\le Y\le y_+,
\end{equation}
and set
\begin{equation}\label{eq:lower-mass-upper}
 q=y_+-v_-,\qquad e=z-y_-,\qquad p=v_+-p_{d-1}.
\end{equation}
These bound from above the actual masses $q_0=|Q|/r$, $|U|/r$,
and $|P|/r$, respectively.  They need not be attained simultaneously.
To see that $q_0>0$, suppose $Q$ were empty. Then the inner closed ball
would retain the full minimum outdegree despite having mass below
$\tau$.

Use the deletion-strip widths
\[
 s=2,\ldots,d-1,\quad\hbox{and}\quad s=G+1.
\]
Their stock bounds are
\begin{equation}\label{eq:lower-stocks}
 M_s=v_+-p_{d-s-1}\quad(s<d),\qquad M_{G+1}=v_+.
\end{equation}
The last option weights the whole ball and uses no deep augmentation.
Since $L<G$, its term $\lfloor L/(G+1)\rfloor$ is zero.

Here is the exact interface with the repair argument.  Let $\lambda$
be an exposure threshold, let $a$ be the mass deleted from the frontier,
and suppose $\lambda+a<1$.  In either the no-gate repair, or the
single-gate repair with an acceptable return of charged length $J$,
the repaired graph has outgoing mass at least one and weighted order
at most
\begin{equation}\label{eq:lower-repair-interface}
 v_++\frac{(M_s-1)(\lambda+a)+\lambda}{1-\lambda-a}.
\end{equation}
A cycle of length $L$ in it gives a positive original closed walk of
length at most $L+\lfloor L/s\rfloor+J$.  These assertions are
Lemma~\ref{lem:strip}, Lemma~\ref{lem:gate}, and
Proposition~\ref{prop:repair-anchor}.
In particular, for
\[
 K=A_{s,J}-v_+>0,\qquad D=K+M_s-1>0,
\]
a repair is impossible whenever
\begin{equation}\label{eq:lower-repair-allowance}
 a<\frac{K-(K+M_s)\lambda}{D}.
\end{equation}
We use only $M_s>1$.  On the positive part of the right side this also
ensures $\lambda+a<1$.  At threshold zero the allowance is $K/D<1$.
The graph constructions use closed balls. Their limiting formulas are
written here for positive balls.  Section~\ref{sec:balls}'s twin
argument justifies this convention, and all excluding comparisons
below are strict.

There is a useful preliminary exclusion at the outer cut.  For any
$2\le s\le d+1$, put $A=A_{s,0}$ and $u=p_{d+1-s}$.  By
Lemma~\ref{lem:lower-sharp-strip}, the enclosure is impossible if
\begin{equation}\label{eq:lower-shifted}
 0\le e<1,\qquad A-y_+>0,\qquad
 A-y_+>e(A-u).
\end{equation}
This is the same no-deletion construction one layer farther out.

\subsection{How much of the frontier is covered?}

For each gate, the frontier vertices that send an edge to it and those of positive exposure that miss it are disjoint. Their combined mass is at most $p$, so their mean masses for a uniformly chosen gate must also sum to at most $p$. We first bound the covered mass from below using cuts without a gate. Short returns will supply the lower bound for the missed mass.

For $v\in P$, write $x(v)=|N^+(v)\cap Q|/r$ for its exposure,
and let
\[
 H(\lambda)=r^{-1}|\{v\in P:x(v)>\lambda\}|.
\]
The mean covered frontier mass, when a gate is chosen
uniformly, equals
\begin{equation}\label{eq:lower-covered-mean}
 C_{\mathrm{act}}=\frac1{q_0}\int_P x(v)\,d\mu(v),
 \qquad \mu(\{v\})=1/r.
\end{equation}
For any no-gate strip, put $K=A_{s,0}-v_+>0$, $M=M_s>1$,
$D=K+M-1$, and $S=K+M$.  Deleting all frontier vertices of exposure
greater than $\lambda$ and using
\eqref{eq:lower-repair-allowance} gives the entire exposure-tail bound
\begin{equation}\label{eq:lower-tail}
 H(\lambda)\ge \frac{(K-S\lambda)_+}{D}.
\end{equation}
Here $x_+=\max\{x,0\}$.  Since $H(q)=0$ and $H(0)\le p$, either
of the strict inequalities
\begin{equation}\label{eq:lower-direct}
 K>qS\qquad\hbox{or}\qquad K>pD
\end{equation}
already excludes the enclosure.  Otherwise integration of
\eqref{eq:lower-tail}, using $q_0\le q$, gives
\begin{equation}\label{eq:lower-triangle}
 C_{\mathrm{act}}\ge C_s^{\mathrm{tri}}
 :=\frac{K^2}{2qDS}.
\end{equation}
This estimate remains valid when $q\ge1$.  Its positive tail ends at
$K/S<1$. If it extended beyond the actual $q_0$, that fact would
already contradict $H(q_0)=0$.

If $q<1$, a frontier vertex $v$ retains outgoing mass at least $1-x(v)$
in the inner cut. All earlier vertices retain their full outgoing mass.
Since $1/(1-x)=1+x/(1-x)$, the reciprocal-degree sum in the twin limit
is at most $V+\int_P x(v)/(1-x(v))\,d\mu(v)$. The harmonic inequality gives
\begin{equation}\label{eq:lower-moment}
 \int_P\frac{x(v)}{1-x(v)}\,d\mu(v)\ge F-V\ge F-v_+.
\end{equation}
Because $x(v)\le q$, this gives
\begin{equation}\label{eq:lower-harmonic-covered}
 C_{\mathrm{act}}\ge C_0
 :=\max\left\{0,\frac{(1-q)(F-v_+)}q\right\}.
\end{equation}
For $q\ge1$ we simply set $C_0=0$.

The tail and the moment can be combined without counting the same
incidences twice.  If $0\le a\le q<1$ and $0\le x\le q$, then
\begin{equation}\label{eq:lower-interpolation}
 \frac{x}{q}\ge
 \frac{(1-q)(1-a)}q\frac{x}{1-x}+\min\{x,a\}.
\end{equation}
After multiplication by $q(1-x)$, the difference is
$x(1-q)(a-x)$ for $x\le a$, and $(x-a)(q-x)$ for $x\ge a$.
Integrating \eqref{eq:lower-interpolation} and using layer cake yields
\[
 C_{\mathrm{act}}\ge(1-a)C_0+
 \int_0^a\frac{(K-S\lambda)_+}{D}\,d\lambda.
\]
The choice $a=(K-C_0D)_+/S$, which lies in $[0,K/S]\subseteq[0,q]$
after \eqref{eq:lower-direct} has failed, gives
\begin{equation}\label{eq:lower-mixed}
 C_{\mathrm{act}}\ge C_s^{\mathrm{mix}}
 :=C_0+\frac{(K-C_0D)_+^2}{2DS}.
\end{equation}
The same derivation works with any rounded-down value of $C_0$.
Let $C$ be the largest of $C_0$ and the applicable bounds
\eqref{eq:lower-triangle} and \eqref{eq:lower-mixed}. The mixed bound
\eqref{eq:lower-mixed} requires $q<1$. The computation uses it only
when the rounded value of $C_0$ is positive.  These are
alternative lower bounds on the same covered mass, so we take their
maximum.  If $C>p$, there is already a contradiction.

\subsection{One exceptional set for all short returns}

For the rest of the argument fix
\begin{equation}\label{eq:lower-eta}
 \varepsilon_0=\frac1{20},\qquad m=\left\lfloor\frac{G-1}{2}\right\rfloor.
\end{equation}
Call a frontier vertex heavy if its exposure exceeds $(1-\varepsilon_0)q$.
Let $E\subseteq Q$ consist of all gates having a path to a heavy vertex
whose length, plus one, is at most $m$.  This set is chosen once,
before any return length or strip width is selected.

\begin{lemma}[The common exceptional set]\label{lem:lower-exception}
The proportion of gates in $E$ is at most $2\varepsilon_0=1/10$.
\end{lemma}
\begin{proof}
Let $N=|Q|$ and $M=|E|$, and choose one witnessing path for each
gate in $E$.  Its chosen heavy endpoint misses fewer than
\[
 r\{q_0-(1-\varepsilon_0)q\}\le\varepsilon_0 rq_0=\varepsilon_0 N
\]
gates.  On $E$, draw an arc from $u$ to $v$ if the heavy
endpoint chosen for $u$ points to $v$.  A loop is impossible because
one would give a closed walk of length at most $m$.  It has no pair
of opposite arcs, since that would give a closed walk of length at
most $2m<G$.  Its number of arcs is therefore at most $M(M-1)/2$,
but is greater than $M(M-\varepsilon_0 N)$ when $M>0$.  Thus
$M<2\varepsilon_0 N$, and the case $M=0$ is immediate.
\end{proof}

It follows that a gate outside $E$ cannot reach any heavy endpoint
within any of the charged lengths used below.  This common choice is
what permits us to maximize over return lengths and strip widths
without paying a new exceptional-set cost each time.

\subsection{The two return estimates}

Suppose first that
\begin{equation}\label{eq:lower-reserves}
 X:=\tau(1-e)>q,
 \qquad Z:=\tau\{1-(1-\varepsilon_0)q\}>0.
\end{equation}
If either condition fails, the return test is omitted.  Notice that
these conditions allow $q\ge1$.

Let $f_k$ be the fraction of gates having a path of at most $k$ edges
to the inner ball, staying in $Q$ before its first exit.  Starting
from the entire set of gates with no such return, explore for $k$
steps within $Q$.  While no exit has occurred, each reached vertex has
outgoing mass at least $1-e$ there, since its only possible heads beyond
the inner ball and $Q$ are in $U$.  Iterating
\eqref{eq:lower-set-growth} gives
\[
 q_0\ge\rho^k q_0(1-f_k)+X(1-\rho^k)
\]
if the slow set is nonempty.  Rearrangement, and the alternative
that the slow set is empty, give the cumulative rank bound
\begin{equation}\label{eq:lower-rank}
 f_k\ge u_k:=\min\left\{1,
 \frac{X-q}{q}(\rho^{-k}-1)\right\}.
\end{equation}

For a fixed gate, call a frontier vertex covered if it points to
that gate, and missed otherwise.  Only positive-exposure missed
vertices need be counted. Let their mass be $h$.  Take a gate outside
$E$ with a first return of length at most $k$.  If this return enters
a missed frontier vertex, explore those missed vertices until
reaching a deeper vertex, a zero-exposure vertex, a covered vertex,
or a heavy vertex. If the first return already lands at one of these vertices, the second exploration takes no edges. While no such exit has occurred, the visited vertices
are light and have outgoing mass at least $1-(1-\varepsilon_0)q$ after $Q$
is removed.  Starting from the entry vertex and iterating
\eqref{eq:lower-set-growth}, a failure to exit for $\ell$ further
steps forces
\begin{equation}\label{eq:lower-second-clock}
 h\ge R_\ell:=Z(1-\rho^\ell).
\end{equation}
The singleton starting mass can only improve this estimate.

Choose $\ell\ge1$ with $k+\ell+1\le m$.  A covered exit closes a
forbidden original walk. A heavy exit would put the chosen gate in
$E$.  A deeper or zero-exposure exit supplies an acceptable terminal
for the single-gate repair.  Its charged length is
$J=k+\ell+1$. This counts the final terminal-to-head edge, while
the edge entering the gate is already a baseline auxiliary edge.

For this repair define
\begin{equation}\label{eq:lower-return-allowance}
 a_J=\min\left\{p,
 \max_{\substack{s:\ A_{s,J}>v_+\\ M_s>1}}
 \frac{A_{s,J}-v_+}{A_{s,J}-v_++M_s-1}\right\},
\end{equation}
with an empty maximum equal to zero.  If
$h<\min\{R_\ell,a_{k+\ell+1}\}$, the second exploration exits in
time and the threshold-zero repair contradicts the auxiliary
anchor.  Thus every such nonexceptional gate misses mass at least
\begin{equation}\label{eq:lower-H}
 H_k=\max_{1\le\ell\le m-k-1}
 \min\{R_\ell,a_{k+\ell+1}\},
\end{equation}
where an empty maximum is zero.

The anchors are nondecreasing with the girth threshold. Hence
$A_{s,J}$ and $a_J$ are nonincreasing in $J$.  The allowance in
\eqref{eq:lower-return-allowance} increases with its positive
numerator when $M_s>1$.  Therefore $H_k$ is nonincreasing in $k$.
After removing $E$, at least $(u_k-2\varepsilon_0)_+$ of all gates have
returned by time $k$.  Put $v_k=(u_k-2\varepsilon_0)_+$ and $v_0=0$.
For any $N$ covering the nonzero terms,
\begin{equation}\label{eq:lower-incidence-test}
 C+\sum_{k=1}^{N}(v_k-v_{k-1})H_k\le p
\end{equation}
is necessary.  Indeed the sum is a lower bound for the mean missed
positive-exposure mass, whereas $C$ bounds the mean covered mass.
For each gate these are disjoint subsets of $P$.

Earlier returns give larger lower bounds on the missed mass. This allows us to use the cumulative fractions $v_k$ even when exposure, return time and membership in $E$ are dependent. Put
$H_{N+1}=0$.  Summation by parts gives
\begin{equation}\label{eq:lower-parts}
 \sum_{k=1}^{N}(v_k-v_{k-1})H_k
 =\sum_{k=1}^{N}v_k(H_k-H_{k+1}).
\end{equation}
Every coefficient on the right is nonnegative.  Each lower bound
on a cumulative rank can therefore be used separately.  In
particular, it is safe to round cumulative ranks down before taking
their differences.

\paragraph{Finite verification.}
Starting with $T_G\ge\max(2,G/2)$ for $3\le G\le8$, apply these estimates in increasing order of $G$, and at each girth in increasing order of radius. The output is a lower bound $p_i$ for the positive $i$-ball at every vertex. Lemma~\ref{lem:complement} converts the two complementary entries into a lower bound for $T_G$, available at all subsequent steps. Appendix~\ref{sec:arithmetic} gives the precise rounded recurrence and proves that all the boxes it discards are impossible for actual graphs. It checks all 171 girths in \eqref{eq:lower-result}. The smallest excess over $G-4$ is $0.006576$, at $G=60$. This proves $E(k)$ through $k=175$. We turn to the argument that excludes a first failure above this range.

\section{Excluding a first failure above 175}\label{sec:upper}

The high-range argument uses the last three layers of a small forward ball.
If either of the outer two layers is appreciably smaller than one degree
unit, a strip repair gives a short cycle. Otherwise both have nearly one
degree unit. Call the vertices in the penultimate layer gates, and order
them by their shortest directed paths back into the inner ball. A gate
receiving arcs from all but a small mass of the relevant preceding-layer
vertices gives either a successful repair or a short directed path to a vertex of that
layer which sends arcs to almost every gate. Consider the gates that admit such paths. Draw an arc from one of them to another when the endpoint chosen for the first sends an arc to the second. If there are too many such gates, this relation contains a short directed cycle. A directed triangle in this relation would
concatenate three paths to give a short closed walk. Counting, at every
exposure threshold, the preceding-layer vertices with no arc to each
remaining gate produces the final contradiction.

The layer notation in the two parts refers to the same geometry. In Section~\ref{sec:lower}, $d$ denotes the inner cut radius. Here $d$ denotes the first stopping radius, two steps farther out.
\begin{center}
\begin{tabular}{@{}lll@{}}\toprule
Quantity & Bounded range & Unbounded range\\\midrule
$P,Q,U$ in order from the root & $S_d,S_{d+1},S_{d+2}$ & $S_{d-2},S_{d-1},S_d$\\
Unit for layer mass & $r$ & $w=r/(1+3/t)$\\
Target girth & $G$ & at least $L+4$\\
Outer-layer size & $|U|\le er$ & $|U|=Ew$\\
Heavy exposure threshold & $(1-\varepsilon_0)q$ & $(1-e)q$\\
\bottomrule\end{tabular}
\end{center}
Thus $e$ changes from an outer-layer mass bound to a heavy-exposure
parameter; the $E$ used here for outer-layer mass is unrelated to the
exceptional gate set $E\subseteq Q$ in Section~\ref{sec:lower}.

The numerical part of this argument is Proposition~\ref{prop:policy175} in
Appendix~\ref{sec:policy}.  It consists of four regions in two shell-size
parameters and two continuous allowance functions in each region.  The
present section proves the graph statements to which those inequalities
apply, including the induction needed to use a girth bound on a repaired
graph.

\subsection{What the preceding integer cap implies}

For a positive integer $k$, let $E(k)$ assert that there is no finite
simple loopless digraph of positive minimum outdegree, girth at least $k+4$,
and order-to-minimum-outdegree ratio strictly less than $k$.

\begin{proposition}\label{prop:high}
If $E(k)$ holds for every positive integer $k\le175$, then it holds
for every positive integer $k$.
\end{proposition}

We prove the proposition over the remainder of this section. Suppose it fails. Take the least integer $L\ge176$ for which $E(L)$ fails and choose a witnessing digraph $D$. It has $g\ge L+4$ and $t=n/r<L$. Applied to this very graph, $E(L-1)$ gives
\[
                   175\le L-1\le t<L .
\]
The same preceding case also controls every induced subgraph of $D$.

\begin{lemma}[Degree inside a vertex set]\label{lem:induced-cap}
For each nonempty $S\subseteq V(D)$,
\begin{equation}\label{eq:upper-row}
 \min_{v\in S}|N^+(v)\cap S|\le\frac{|S|}{L-1}<\frac{|S|}{t-2}.
\end{equation}
\end{lemma}
\begin{proof}
Write $a=\delta^+(D[S])$. The first inequality holds if $a=0$. Otherwise $D[S]$ has girth at least $L+4$. If $a>|S|/(L-1)$, then $D[S]$ has ratio less than $L-1$ and girth at least $(L-1)+4$, contrary to $E(L-1)$. The second inequality follows from $t<L$.
\end{proof}

By Lemma~\ref{lem:root-atom}, taking the same number of independent copies of every vertex preserves $t$ and $g$, so the lemma holds for every vertex set in the enlarged graph as well. We can thus make $r$ as large as needed to absorb the one-vertex error in a closed ball while keeping the ratio fixed.

Adding shortcuts can lower the girth, so Lemma~\ref{lem:induced-cap} cannot by itself give a short cycle in a repaired graph. We instead use the smaller ratio of that graph.  Suppose
one has first constructed a weighted repaired graph, bounded its ratio by
$x\ge0$, and proved the strict numerical inequality
\begin{equation}\label{eq:upper-safe-budget}
       \left(1+\frac1s\right)(x+6)+J_{\mathrm{ret}}<t+4,
       \qquad s\ge2,\quad J_{\mathrm{ret}}\ge0.
\end{equation}
Since $x+6>0$, the left side is at least $x+6$, so
$x<t-2<L-2$.  Realize rational weights by independent twins. For real
weights, approximate them from above on this finite graph.  The approximation
can be small enough that its actual ratio $a$ is less than $L-1$ and that
the strict inequality survives.  Set $k=\lfloor a\rfloor+1$. Since $k<L$,
$E(k)$ holds by the hypothesis when $k\le175$, and by minimality of $L$
otherwise. It gives
\begin{equation}\label{eq:upper-auxiliary}
        g_{\mathrm{aux}}\le k+3=\lfloor a\rfloor+4\le a+4.
\end{equation}
The strict upper integer $\lfloor a\rfloor+1$ also covers integral $a$.
Any gate loop already gives an original closed walk of length
$1+J_{\mathrm{ret}}<t+4$ by \eqref{eq:upper-safe-budget}. Strip-repair edges
strictly drop levels and cannot be loops.  Thus the auxiliary graph to
which a cap is applied is simple and loopless, with coincident edges counted
only once.  The bound in \eqref{eq:upper-auxiliary} is stronger than the allowance $a+6$
in \eqref{eq:upper-safe-budget}.  The lifting lemmas of
Section~\ref{sec:repair} therefore give an original closed walk shorter than
$t+4$, a contradiction.  Thus every later use of a numerical allowance $6$
is justified by the smaller-ratio argument. The allowance $6$ is a conservative choice: its two units beyond the earlier-cap bound give the convenient separation $x<t-2$ before that cap is invoked. It also makes the additive score coefficients used below nonnegative, as checked in Appendix~\ref{sec:policy}.

\subsection{The first stopping ball and its order saving}

Put
\[
 \phi=1+\frac3t,\qquad w=\frac r\phi,\qquad
 H=\lfloor t+4\rfloor,\qquad
 j=\lfloor H/2\rfloor,\qquad k=\lceil H/2\rceil.
\]
Since $H=\lfloor t+4\rfloor>t+3$ and $w=r/(1+3/t)$, we have
$Hw>(t+3)r/(1+3/t)=tr=n$.
Write $F_i(o)$ for the positive forward ball of radius $i$ and
$B_i(o)=F_i(o)\cup\{o\}$ for the closed ball.  Positive forward and backward
balls of complementary radii $j,k$ about the same root are disjoint, since
an intersection would close a positive walk of length at most $H<g$.
Summing over roots, the total sizes of backward and forward balls of a
given radius agree.  There is therefore a root $o$ such that
\begin{equation}\label{eq:upper-root}
                       |F_j(o)|+|F_k(o)|\le n-1.
\end{equation}
Because $Hw>n$, there is a first $1\le d\le k$ with
\begin{equation}\label{eq:upper-stop}
       |F_d(o)|\le dw,\qquad |F_i(o)|>iw\quad(1\le i<d).
\end{equation}
Since $k+1<g$, a vertex in any of these positive balls has no edge back to its root. This will identify the exterior heads with the next layer.

\begin{lemma}[Stopping layers]\label{lem:stopping}
We have $d\ge3$.  If $P,Q,U$ are the distance layers $d-2,d-1,d$, then
\begin{equation}\label{eq:upper-half}
               2|F_{d-1}(o)|+|U|\le n-1.
\end{equation}
After taking $r$ sufficiently large, every suffix of $a$ layers ending at
$U$ has size at most $aw$, including a suffix containing the root.
Writing
\begin{equation}\label{eq:upper-shells}
 \frac{|P|}{w}=p,\qquad \frac{|Q|}{w}=q=1-\frac bt,
 \qquad \frac{|U|}{w}=E=1-\frac Rt,
 \qquad c_t=2+\frac Rt-q=1+\frac{R+b}{t},
\end{equation}
we consequently have
\begin{equation}\label{eq:upper-feasible}
            R\ge0,\qquad b\ge-R,\qquad p\le c_t,
            \qquad q>0,\quad E>0.
\end{equation}
\end{lemma}

\begin{proof}
The first radius cannot stop, since $|F_1(o)|\ge r>w$.  Put
$a=|F_1(o)|\ge r$.  A vertex of $F_1(o)$ with fewer than $a/(t-2)$ internal
heads has all its other heads in the second layer. None can be the root.
Hence
\[
 |F_2(o)|>a+r-\frac{a}{t-2}
      \ge2r-\frac r{t-2}>2w,
\]
where the last inequality holds for $t>3$.  Thus $d\ge3$.

If $d\le j$, both balls in \eqref{eq:upper-root} contain $F_d(o)$, which
implies \eqref{eq:upper-half}.  Otherwise $d=k=j+1$, and
\eqref{eq:upper-half} is exactly \eqref{eq:upper-root}.  Subtract the earlier
strict inequalities in \eqref{eq:upper-stop} from its final weak inequality
to obtain the suffix bounds.  For a suffix containing the root use
$|B_d(o)|\le dw+1\le(d+1)w$, arranging $w\ge1$. Earlier nonexistent layers
are empty.  The suffixes of lengths one, two, and three give the first three
assertions of \eqref{eq:upper-feasible}.

Apply \eqref{eq:upper-row} to $F_{d-1}(o)$ and $F_{d-2}(o)$.  Each has order
at most $n/2$, and its exterior heads lie in $U$ or $Q$, respectively.
Thus both $q$ and $E$ exceed
$\phi(1-t/[2(t-2)])>0$.  This also allows us to arrange $qw>1/2$.
\end{proof}

The saving in \eqref{eq:upper-half} is more useful than a bare half-order
bound.  Cutting before $Q$ and deleting $yw$ vertices of $P$ leaves order,
divided by $r$, at most
\begin{equation}\label{eq:upper-credit}
       \frac t2-\frac{q+E/2}{\phi}-\frac y\phi+\frac1{2r}.
\end{equation}
In particular this cut has order strictly below $n/2$ once $qw>1/2$.

\subsection{Far cuts and the refined near-cut score}

First suppose $R\ge F=11$.  Cut just before $U$.  The outward loss is $Ew$,
and the frontier-only version of Lemma~\ref{lem:strip} uses a strip of mass
at most $s+R/t$ in units of $w$.  Since $0<E=1-R/t<1$,
\[
                (s+R/t)(1-R/t)\le s.
\]
If instead $R<F$ and $b\ge F$, cut just before $Q$.  Here the outward loss
is $qw$ and the strip mass is at most $s+(R+b)/t$, so
\[
       (s+(R+b)/t)(1-b/t)\le s+F/t.
\]
In either case $\phi$ minus the outward loss in units of $w$ is at least
$(3+F)/t$.  The repaired ratio is therefore at most
\[
                  x_{\mathrm{far}}
                  =\frac t2+\frac12+\frac{ts+F}{3+F}.
\]
The term $1/2$ bounds the retained root contribution $1/(2r)$.
There is no gate return.  At $s=3$, for every $t\ge T=175$,
\begin{align*}
 \frac{(1+1/s)(x_{\mathrm{far}}+6)-4}{t}
 &\le \left(1+\frac13\right)
       \left(\frac12+\frac{3+11/175}{14}\right)
       +\frac{(1+1/3)(6+1/2)-4}{175}\\
 &=\frac{724}{735}<1.
\end{align*}
The earlier-cap rule \eqref{eq:upper-safe-budget} now excludes both cases.
It remains to consider
\begin{equation}\label{eq:upper-near}
                         0\le R<11,\qquad -R\le b<11.
\end{equation}

For $v\in P$ define its exposure to $Q$ by
$x(v)=|N^+(v)\cap Q|/w$.  Fix an exposure threshold $\lambda\ge0$ and a
gate $v_0\in Q$.  Delete exactly the vertices of $P$ with exposure greater
than $\lambda$ which have no arc to $v_0$. Let their mass be $y$ and put
$\Delta=\lambda+y$.  If a path from $v_0$ reaches a low vertex
($x\le\lambda$) or a deeper vertex, the gate construction of
Section~\ref{sec:repair} applies.  Its strip, before deletion, has mass at
most $s+c_t$, since appending $Q,U$ makes a suffix of $s+3$ layers.
All deleted vertices lie in that strip.  Combining its weighted excess with
\eqref{eq:upper-credit} gives the sharper ratio bound
\begin{equation}\label{eq:upper-ratio}
 x_{\mathrm{gate}}\le
 \frac t2-\frac{q+E/2}{\phi}
 +\frac{(s+c_t-\phi)\Delta+\phi\lambda}
             {\phi(\phi-\Delta)}+\frac1{2r}.
\end{equation}
Indeed the two terms involving the deleted mass combine as
\[
 -\frac y\phi+
 \frac{(s+c_t-y)\Delta}{\phi(\phi-\Delta)}
 =\frac{(s+c_t-\phi)\Delta+\phi\lambda}
             {\phi(\phi-\Delta)}.
\]
For $\Delta<1$, this expression increases with $\Delta$. Here
$s+c_t>\phi$.  If the path reaches a vertex already sending an arc to $v_0$,
it closes an original walk directly.

For the test without a gate, delete every vertex with exposure greater than
$\lambda$.  Keeping the credit in \eqref{eq:upper-credit}, but discarding
the additional saving from deleted vertices, gives
\begin{equation}\label{eq:upper-nogate-ratio}
 x_{\mathrm{no\ gate}}\le
 \frac t2-\frac{q+E/2}{\phi}
 +\frac{(s+c_t)\Delta}{\phi(\phi-\Delta)}+\frac1{2r}.
\end{equation}

Both near-cut stock bounds also cover shallow cuts. If the cut radius
$d_{\mathrm{cut}}=d-2$ satisfies $d_{\mathrm{cut}}\le s$, use the whole
closed ball as the strip. Its mass $M$ satisfies
$M+q+E=|B_d(o)|/w\le d+1\le s+3$, so $M\le s+c_t$ also in this case.
For the far cuts above, if the cut radius $d_{\mathrm{cut}}<s$, adjoining
the last one or two omitted layers gives the corresponding bound $s+1$
or $s+2$ on the total mass. Thus every shallow cut includes the root
before taking any limit.

For completeness, here is the precise passage to the scalar scores in
Appendix~\ref{sec:policy}. In units of $t$, the required inequality
\eqref{eq:upper-safe-budget} reads exactly
\[
 \frac{(1+1/s)(x+6)-4}{t}+\frac{J_{\mathrm{ret}}}{t}<1.
\]
The first term is the normalized repair budget; the second is the
normalized return charge. On a rectangle
$L_0\le R\le U_0$, $b_0\le b\le b_1$, let
\begin{align*}
 q_-&=1-\max(0,b_1)/T,&q_+&=1+\max(0,-b_0)/T,\\
 P_*&=1+(U_0+b_1)/T,&
 C_{\mathrm{ord}}&=\frac{q_-+(1-U_0/T)/2}{\phi_T},
       \qquad \phi_T=1+3/T.
\end{align*}
Then $q_-\le q\le q_+$, $c_t\le P_*$, and
$(q+E/2)/\phi\ge C_{\mathrm{ord}}$.  Moreover
\[
             t\phi(\phi-h)=t(1-h)+3(2-h)+9/t.
\]
If $\Delta\le h<1$ and $\lambda\le\lambda_*$, the normalized gate budget
$((1+1/s)(x_{\mathrm{gate}}+6)-4)/t$ is bounded by the following
deterministic score plus the root error:
\begin{equation}\label{eq:upper-score}
 \left(1+\frac1s\right)
 \left[\frac12+
 \frac{(s+P_*-1)h+\phi_T\lambda_*}
      {T(1-h)+3(2-h)}\right]
 +\frac{(6-C_{\mathrm{ord}})(1+1/s)-4}{T}.
\end{equation}
The root error is at most $(1+1/s)/(2rt)$ and tends to zero as
$r\to\infty$; it is not part of the displayed deterministic score.
For the no-gate score replace the numerator by $(s+P_*)h$.
The appendix checks that the displayed additive coefficients are
nonnegative. Thus replacing $t$ by $T$ has the asserted direction.
The strict successful-score inequalities verified in the appendix have
a uniform positive margin on the compact rank and threshold intervals
used below, across the finitely many regions. Choose the uniform twin
scale so that the root error is smaller than these margins. For each
resulting finite repair, a sufficiently close rational approximation of
its weights preserves the remaining strict margin. No infinite graph or
limiting counterexample is used.

\subsection{Return times in two consecutive layers}

We need information about gates at two kinds of exposure threshold. At threshold zero we count all missed vertices of positive exposure. At positive thresholds a missed vertex with few heads in the next layer costs little to keep in the cut. To use both counts for the same gates, we use the following parameters on each region.
\begin{itemize}
\item $z$ is the proportion of gates under consideration, in order of fastest return. The parameter $e$ is the fraction of the gate layer that a heavy vertex may miss.
\item $\Delta_*$ is an upper allowance for exposure plus deletion in a repair without a gate. The factor $\beta$ chooses the upper endpoint of the positive exposure thresholds.
\item $h_0(u)$ and $h_1(u)$ bound the exposure-plus-deletion quantity $\Delta=\lambda+y$ for a repair through the gate of rank $u$. Below these bounds, a low or deeper endpoint gives a short cycle after charging its return. The functions are nonincreasing on $[0,z]$. With $f=z-(1619/1000)e$, the first applies at threshold zero and the second throughout $[q(1-f),\beta q]$. The rational choice $1619/1000>(1+\sqrt5)/2$ gives the exceptional-gate fraction bound $(1619/1000)e$ via Lemma~\ref{lem:golden} below.
\end{itemize}
Appendix~\ref{sec:policy} gives these data with $1-f\le\beta$, $\beta q<\Delta_*<q$, a strict no-gate bound at $\Delta_*$, and a strict combined bound on the cost of repair and return. Here we derive the geometric restrictions which make such data useful.

Fix one of the four rectangles covering \eqref{eq:upper-near} and its
parameters from Proposition~\ref{prop:policy175}.  A vertex of $P$ is called
heavy when its exposure exceeds $(1-e)q$.  Order the physical gates of $Q$
by their shortest distance to $B_{d-2}(o)$ along paths whose earlier vertices
are in $Q$.  These distances are finite, since a nonexiting reachable subset
of $Q$ would contradict the first positive growth bound below.  Give $Q$
uniform probability and represent its gates by consecutive half-open
intervals of length $1/|Q|$ partitioning $[0,1)$. Thus every rank
$0\le u<1$, including an internal interval endpoint, belongs to one
physical gate. The whole slow suffix starting at that gate is nonempty
and has mass at least $q(1-u)>0$ in units of $w$. All four policy choices
have $z<1$, so every rank used in the prefix $[0,z]$ has this interpretation.

\begin{lemma}[Ordinary return clock]\label{lem:ordinary-clock}
Put
\[
 \tau_t=1-2/t,\qquad X_t=\tau_t(3+R),\qquad
 Y_t=\tau_t(3+et+(1-e)b).
\]
Suppose a gate of rank $0\le u<1$ misses mass $y$ of the vertices above threshold
$\lambda$, where $X_t>q$ and $0\le y<Y_t$.  There is a path from the gate
to a low, covered, deeper, or heavy vertex whose length, plus one terminal
edge, divided by $t$ is at most
\begin{equation}\label{eq:upper-clock}
 J_t(u,y)=\frac3t+
 \tau_t\log\left(1+\frac{qu}{X_t-q}\right)
 -\tau_t\log\left(1-\frac y{Y_t}\right).
\end{equation}
Here ``covered'' means having an arc to the selected gate, and ``deeper''
means belonging to $B_{d-3}(o)$.
\end{lemma}

\begin{proof}
For a nonempty reached subset of $Q$ of mass $x$, use \eqref{eq:upper-row} on that
original subset.  Until an inward exit occurs, only heads in $U$ are lost.
The next reached set consequently has mass greater than
\[
 x+\phi-E-\frac{x}{t-2}
             =x+\frac{X_t-x}{t-2}.
\]
Starting from the whole slow suffix, each nonexiting update multiplies the
deficit below $X_t$ by less than $1-1/(t-2)$.  It cannot grow past $q$.
Inverting this geometric decrease, and using
$-\log(1-1/(t-2))\ge1/(t-2)$, bounds the first inward-exit distance by
\[
              1+(t-2)\log\frac{X_t-q+qu}{X_t-q}.
\]
An exit found from any vertex of the slow suffix also bounds the selected
gate's shortest exit distance, by the ordering of the gates.

Follow a shortest exit from the selected gate.  Unless it has already
reached one of the four stated alternatives, it reaches a missed, high,
nonheavy vertex of $P$.  Continue a breadth-first search confined to those
vertices, stopping at the same alternatives.  The available mass is at most
$y$.  No vertex in $P$ has heads beyond $Q$, and a nonheavy vertex loses at most
$(1-e)q$ mass to $Q$.  For a reached mass $x$, the induced-set estimate
therefore gives the nonexiting update
\[
 x+\phi-(1-e)q-\frac{x}{t-2}
             =x+\frac{Y_t-x}{t-2}.
\]
Bounding the initial deficit by $Y_t$, geometric-deficit inversion bounds
this second stage by $1+(t-2)\log(Y_t/(Y_t-y))$.  Add one terminal edge.
The resulting three unit costs and the two logarithms give
\eqref{eq:upper-clock}.  All reached sets remain subsets of original $Q$
or $P$, so the argument applies equally to a multisource suffix and to the
search after deletion above the exposure threshold.  Their induced degrees are measured in the original digraph.
\end{proof}

The two logarithms are ordinary exponential-growth estimates.  Their
uniformity on the unbounded range is analytic.  For fixed $u,y$, the rank
term has the integral form
\[
 \tau_t\log\frac{\tau_t(3+R)-q(1-u)}{\tau_t(3+R)-q}
       =\int_{1-u}^{1}\frac{q\,dv}{3+R-qv/\tau_t},
\]
and the light-vertex term equals
\[
       \int_0^y\frac{dx}{3+et+(1-e)b-x/\tau_t}.
\]
Replace $q$ by $q_+$, $R$ by $L_0$, and $b$ by $b_0$.
Both integrands decrease as $t$ increases, because $\tau_t$ and the
second drift denominator increase.  Thus the constants at $T=175$ used in
the appendix dominate every $t\ge T$.

Proposition~\ref{prop:policy175} gives nonincreasing continuous allowances $h_0,h_1$ on
$[0,z]$.  The first applies at $\lambda=0$. The second applies at every
\begin{equation}\label{eq:upper-threshold-interval}
                  q(1-f)\le\lambda\le\beta q,
                  \qquad f=z-\frac{1619}{1000}e.
\end{equation}
If a gate's tail of missed vertices is smaller than $h_i(u)-\lambda$, then
$\Delta<h_i(u)$ and the clock applies with
$y<h_i(u)-\lambda$.  The appendix's ceiling for $h_i$ bounds this light
mass simultaneously on the whole indicated interval.  It supplies an
affine majorant $J_i(u)$ for \eqref{eq:upper-clock}, with
\begin{equation}\label{eq:upper-policy-uses}
       J_i(u)<\frac13,\qquad
       \text{the score in \eqref{eq:upper-score}}+J_i(u)<1.
\end{equation}
The entry edge at the gate already counts as one edge of the auxiliary cycle. The return charge $J_{\mathrm{ret}}$ comprises the path in Lemma~\ref{lem:ordinary-clock} and its terminal edge, so $J_{\mathrm{ret}}/t\le J_i(u)$. At a low or deeper endpoint, \eqref{eq:upper-policy-uses} therefore gives the strict inequality \eqref{eq:upper-safe-budget} for the repaired graph, after the root error is absorbed. The preceding integer case then gives a short cycle.  A covered
endpoint closes a still shorter original walk.  A failed tail bound must
therefore yield a route to a heavy endpoint.

\subsection{One exceptional set for all exposure thresholds}

We use the classical directed-triangle estimate of Caccetta and H\"aggkvist \cite{CH}, also recorded in \cite[\S2.3]{Sullivan}. We include its short proof because the constant controls how many gates can be discarded. Here an oriented digraph is a loopless simple digraph with no pair of opposite arcs; such a pair is called a digon.
\begin{lemma}\label{lem:golden}
Every finite oriented digraph without a directed triangle and with positive
minimum outdegree $d$ has order at least $\tau_0d$, where
$\tau_0=(3+\sqrt5)/2$.
\end{lemma}

\begin{proof}
Let $\tau$ be the infimum of order divided by positive minimum outdegree
over this class.  The class is nonempty, and the edge count gives
$\tau\ge2$.  Trim a member to outdegree exactly $d$.  For any vertex $u$,
its outneighbor set $A$ has size $d$.  The induced graph on $A$ has a vertex
$v$ with at most $d/\tau$ internal heads. This is immediate if its minimum
outdegree is zero, and otherwise follows from the definition of $\tau$.
Thus the positive two-ball of $u$ contains at least $(2-1/\tau)d$ vertices.
It is disjoint from the inneighbors of $u$, by the absence of digons and
triangles.  Choose $u$ of indegree at least $d$.  Including $u$ itself gives
$N/d\ge3-1/\tau+1/d$.  Taking the infimum and dropping the last positive
term yields $\tau\ge3-1/\tau$.  Since $\tau\ge2$, this implies
$\tau\ge(3+\sqrt5)/2$.
\end{proof}

Mark a physical gate if there is any rank in its atom lying in $[0,z]$ and
any allowed threshold at which the missed-tail bound just described fails.
Choose only one witnessing rank, threshold, and route for each marked gate.
This counts a gate once even if it fails at many thresholds or rank points.
Let $B$ be the number of marked gates.  Put an arc from one marked gate to
another when the first gate's chosen heavy endpoint has an original arc to
the second gate.  The chosen route plus that final edge has length less
than $t/3$, by \eqref{eq:upper-policy-uses}.  A loop, digon, or directed
triangle in this relation would therefore give a positive original closed
walk of length less than $t<g$.  The relation is oriented and triangle-free.
Every one of its vertices has more than $B-e|Q|$ outgoing neighbors.

If $B\le e|Q|$, there is nothing to prove.  Otherwise
Lemma~\ref{lem:golden}, with the positive minimum degree of the relation,
gives
\[
 B>\tau_0(B-e|Q|),\qquad
 B<\frac{1+\sqrt5}{2}\,e|Q|
       <\frac{1619}{1000}e|Q|.
\]
The last rational bound follows from
$(1619/1000)^2-1619/1000-1=2161/10^6>0$.
Remove all marked physical gates.  More than $f$ of the prefix $[0,z]$
remains. Retain a measurable part $K$ of measure exactly $f$.
We may split rank atoms at this point because the exceptional relation was formed
on physical gates before any splitting.  Every retained rank satisfies
every required tail bound.  Since $h_i$ is nonincreasing, its average on
any such $K$ is at least its average on the last $f$ portion of the prefix. Thus
\begin{equation}\label{eq:upper-averages}
        H_i=\frac1f\int_{z-f}^z h_i(u)\,du,
        \qquad \frac1f\int_K h_i(u)\,du\ge H_i.
\end{equation}
No independence between exposure, rank, and exceptions is assumed.

\subsection{Integrating the missed incidences}

The same frontier vertex can appear in both incidence estimates. To combine them, weight each vertex according to its exposure $x$. The weights below ensure that each vertex contributes at most its own mass in total. This converts the two tail estimates into a lower bound on the size of the frontier itself.

Let $\mu$ be the exposure distribution of the vertices of $P$, each vertex having
mass $1/w$. Include vertices of exposure zero.  Thus $\mu([0,q])=p$.
By Proposition~\ref{prop:policy175}, the no-gate score is strictly successful whenever
$\lambda+\mu((\lambda,q])\le \Delta_*$.  Consequently
\begin{equation}\label{eq:upper-mu-tail}
          \mu((\lambda,q])>\Delta_*-\lambda\qquad(0\le\lambda\le \Delta_*).
\end{equation}
Indeed $q>\Delta_*$, since if $q\le \Delta_*$ the no-gate test at $\lambda=q$ would
succeed with no deleted vertices.

At rank $u$, let $\mu_u(I)$ be the mass of vertices with exposure in $I$ that miss the gate at that rank. The measure $\mu_u$ is constant on a physical gate's rank interval. For a measurable set $I\subseteq[0,q]$, define the average over the retained ranks by
\[
                     \nu(I)=\frac{1}{f}\int_K\mu_u(I)\,du.
\]
A vertex of exposure $x$ misses fraction $1-x/q$ of all gates. Among
the retained ranks of measure $f$, the missed fraction is therefore at
most $k(x)=\min\{1,(1-x/q)/f\}$. Hence
\begin{equation}\label{eq:upper-domination}
 d\nu\le k(x)\,d\mu,\qquad
               k(x)=\min\left\{1,\frac{1-x/q}{f}\right\}.
\end{equation}
The common exceptional-set argument and \eqref{eq:upper-averages} give
\begin{equation}\label{eq:upper-nu-tail}
 \nu([0,q])\ge H_0,\qquad
 \nu((\lambda,q])\ge H_1-\lambda
     \quad\bigl(q(1-f)\le\lambda\le\beta q\bigr).
\end{equation}
The first conclusion already holds for the positive-exposure missed vertices.
Including exposure zero can only increase it.  The second inequality is
valid even when its right side is negative.

Put $a=q(1-f)$ and $b'=\beta q$. The parameter choice gives
$a\le b'<\Delta_*<q$. We weight the missed-incidence count by $1/k(x)$
up to $b'$, then keep that weight constant beyond $b'$, where the
positive-threshold missed-incidence estimate stops. The remaining weight
is assigned to the original exposure count. This gives the two
nonnegative nondecreasing functions
\[
 V(x)=\min\{1/k(x),1/k(b')\},\qquad U(x)=1-k(x)V(x),
\]
with the continuous extension at $x=q$.  Since $U+kV=1$,
\eqref{eq:upper-domination} implies
\begin{equation}\label{eq:upper-dual-start}
                        p\ge\int U\,d\mu+\int V\,d\nu.
\end{equation}
Here $U=0$ up to $b'$ and
$U(x)=(x-b')/[q(1-\beta)]$ afterwards.  Tail integration using
\eqref{eq:upper-mu-tail} yields
\[
           \int U\,d\mu\ge
                \frac{(\Delta_*-\beta q)^2}{2q(1-\beta)}.
\]
Also $V=1$ up to $a$, $V(x)=qf/(q-x)$ on $[a,b']$, and $V$ is constant
afterwards.  Applying \eqref{eq:upper-nu-tail} gives
\begin{align*}
 \int V\,d\nu
 &\ge H_0+\int_a^{b'}(H_1-x)\frac{qf}{(q-x)^2}\,dx\\
 &=H_0+(H_1-q)\left(\frac f{1-\beta}-1\right)
            +qf\log\frac f{1-\beta}.
\end{align*}
These are ordinary finite-measure tail integrals. Atoms at the thresholds
do not affect the integrals in $dx$.

Combining the two estimates and adding $q$ gives
\begin{equation}\label{eq:upper-dual}
 p+q\ge\frac{V_*}{q}+B_*q+C_*,
\end{equation}
where the scalar coefficients are
\begin{align*}
 V_*&=\frac{\Delta_*^2}{2(1-\beta)},\\
 B_*&=2-f+\frac{\beta^2}{2(1-\beta)}
              +f\log\frac f{1-\beta}-\frac{\beta f}{1-\beta},\\
 C_*&=H_0+\left(\frac f{1-\beta}-1\right)H_1
                         -\frac{\Delta_*\beta}{1-\beta}.
\end{align*}
The coefficient of $H_1$ is nonnegative because $\beta\ge1-f$.
Proposition~\ref{prop:policy175} proves that the right side of
\eqref{eq:upper-dual} is strictly greater than $2+U_0/T$ throughout
$q_-\le q\le q_+$.  But the suffix inequality gives
\[
                    p+q\le2+R/t\le2+U_0/T.
\]
This contradiction proves Proposition~\ref{prop:high}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $k=1,\ldots,4$, the harmonic bound $T_{k+4}\ge(k+4)/2$ implies $E(k)$. For $5\le k\le175$, apply the finite induction at $G=k+4$ in \eqref{eq:lower-result}. Proposition~\ref{prop:high} therefore yields $E(k)$ for every positive integer $k$. In the given digraph take $k=\lfloor n/r\rfloor+1$. Its ratio is strictly less than $k$, so its girth is less than $k+4$. Integrality gives $g\le k+3=\lfloor n/r\rfloor+4$.
\end{proof}

\section{Concluding remarks}
The argument treats both sparse and dense digraphs with the same boundary repair. Its numerical inputs enter where a count of covered incidences must be combined with a count of missed incidences. An explicit lower bound for the two complementary ball sizes, uniform in the girth, could simplify this part. It would suffice to give an explicit formula for lower bounds \(p_j(G)\le |B_j^+(v)|/r\), valid at every vertex \(v\) of every digraph of girth at least \(G\), such that
\[
 p_{\lfloor G/2\rfloor}(G)+p_{\lfloor(G-1)/2\rfloor}(G)\ \ge\ G-4
 \qquad (9\le G\le179).
\]
Such a formula would replace the successive lower bounds in the finite calculation.

A more stringent test is whether the boundary repair alone can give \(g\le n/r+3\). Among the girths in the finite calculation, the first for which the recurrence falls short of $G-3$ is $G=16$, where it gives $12.941806$ in place of $13$. At $G=28$ it gives $T_{28}\ge24.338374$. To reach that bound by the same argument we would need $T_{28}\ge25$. Can one prove this last inequality by allowing the weights to vary within the boundary strip? The lifting argument would still charge a common return only once. The improvement would have to come from lowering the weighted order while retaining enough outgoing head weight.

\paragraph{Data and code.} The ball profiles for all 171 girths, the four sets of parameters and exact margins in Appendix~\ref{sec:policy}, and the programs for reproducing the checks are available at \href{https://github.com/michaeliu4/directed-girth-additive-four/tree/bd96053df110ef617c9a6d4c005afa317316acb1}{\nolinkurl{github.com/michaeliu4/directed-girth-additive-four}}. The README gives the command for running all checks.

\paragraph{AI statement.} The author used AI assistance throughout the development of this work. GPT 6 Astra, Claude Fable 5.2, and Gemini 4 Carbon assisted with proof development, computation, and manuscript preparation or review. The author takes full responsibility for all mathematical results and the contents of this manuscript.

\appendix
\section{Exact arithmetic for the bounded range}\label{sec:arithmetic}
At a fixed girth, the computation builds a lower profile one radius at a time. It proposes a bound for the next ball, encloses the masses of the two intermediate balls, and tries to rule out the whole enclosure using Section~\ref{sec:lower}. Only a successful exclusion increases the proposed bound. Only a completed profile supplies a new girth threshold. The calculations below specify these two inductions, including every rounding direction.
\subsection{A rational recurrence specifying the finite check}

We now give the recurrence in sufficient detail to reproduce the
finite calculation.  All stored masses are multiples of
$B^{-1}$, where $B=10^6$.  Write
\[
 [x]_B=B^{-1}\lfloor Bx\rfloor,
 \qquad \lceil x\rceil_B=B^{-1}\lceil Bx\rceil.
\]
All comparisons and divisions below are rational operations. Only
integer floor and ceiling are used.  Bounds on masses and incidences
are rounded down.  Interval endpoints are enclosing bounds for
arbitrary real masses, not a restriction of graph masses to a grid.

At girth $G$, keep the input $\tau$ fixed throughout the computation
of its profile.  Define the rounded basic update
\begin{equation}\label{eq:lower-rounded-basic}
 \mathcal B(x,y)=\max\left\{
 y+1-\lceil y/\tau\rceil_B,\ 
 \min\left(F-1,y+\left[\frac{F-y}{F-x}\right]_B\right)
 \right\},
\end{equation}
where the second entry is omitted if $y>F-1$.  The numerator in its
retained branch is nonnegative and $F-x\ge1$.  For a current ball
lower bound $x$ at radius $j$, define the no-deletion envelope
\begin{equation}\label{eq:lower-rounded-strip}
 \mathcal S_j(x)=\max\left\{x,
 \max_{\substack{2\le s\le j\\ A_{s,0}>x+1}}
 \min\left(A_{s,0}-1,
 x+\left[\frac{A_{s,0}-x}{A_{s,0}-p_{j-s}}\right]_B\right)
 \right\}.
\end{equation}
An empty inner maximum is omitted.  These rounded lower comparisons are evaluated only at grid arguments and are nondecreasing there. The caps handle inputs
beyond the corresponding harmonic or strip branch.

Initialize two rounded clock sequences by $\gamma_0=s_0=0$ and, for
$1\le k\le G$, set
\begin{equation}\label{eq:lower-rounded-clocks}
 \gamma_k=\gamma_{k-1}+\left[\frac{1+\gamma_{k-1}}{\tau-1}\right]_B,
 \qquad
 s_k=s_{k-1}+\left[\frac{1-s_{k-1}}\tau\right]_B.
\end{equation}
Induction gives $\gamma_k\le\rho^{-k}-1$ and
$s_k\le1-\rho^k$.  Both sequences increase, and $0\le s_k\le1$.

Here is the complete test for one trial $z<\tau$ at radius $d+2$.
Put $v_-=p_d$, $y_0=p_{d+1}$, and
\[
 N(x)=\max\{y_0,\mathcal S_d(x),\mathcal B(p_{d-1},x)\}.
\]
To obtain an upper endpoint for $V$, start with $l=v_-$ and $u=z$.
While $u-l>2/B$, let $x=[(l+u)/2]_B$.  If
\[
 \max\{\mathcal S_{d+1}(N(x)),\mathcal B(x,N(x))\}>z,
\]
replace $u$ by $x$. Otherwise replace $l$ by $x$.  Set $v_+=u$.
For $y_+$ do the same with initial $l=y_0$, $u=z$ and test
\[
 \max\{\mathcal S_{d+1}(x),\mathcal B(v_-,x)\}>z.
\]
Finally set $y_-=N(v_-)$.  Reject the trial enclosure immediately
if $y_->y_+$ or if
\begin{equation}\label{eq:lower-empty}
 \max\{\mathcal S_{d+1}(y_-),\mathcal B(v_-,y_-)\}>z.
\end{equation}
If the actual current mass stays below the relevant cap, apply the unrounded monotone estimate and round its value at the grid lower inputs. If the actual mass reaches the cap, nesting puts the next mass at least at the cap. This dominates the retained comparison for the harmonic cap $F-1$ and likewise for each strip cap $A_{s,0}-1$.

The bisection tests a grid point $x$. If an actual mass is at least $x$, the unrounded monotone growth implication gives the next mass at least the value of its rounded lower comparison at $x$. Applying this implication at two successive radii justifies discarding every mass above $x$ when the result exceeds $z$. The masses of an actual graph can lie between grid points. Every remaining feasible pair lies in the single rectangle
\eqref{eq:lower-enclosure}.  An endpoint bisection only discards
values ruled out by monotone necessary inequalities. It does not
divide that rectangle into further regions.

Compute $q,e,p$ by \eqref{eq:lower-mass-upper}.  First apply all
outer-cut tests \eqref{eq:lower-shifted}.  If none succeeds and
$q\le0$ or $e<0$, the test is inconclusive. Otherwise apply these tests in order.
\begin{enumerate}
\item Set
\[
 c_0=\begin{cases}
 [(1-q)(F-v_+)/q]_B,&q<1\hbox{ and }F>v_+,\\
 0,&\hbox{otherwise}.
 \end{cases}
\]
For each stock with $K=A_{s,0}-v_+>0$ and $M_s>1$, apply
\eqref{eq:lower-direct}.  If neither strict comparison succeeds,
retain
\[
 \left[\frac{K^2}{2q(K+M_s-1)(K+M_s)}\right]_B.
\]
When $c_0>0$ also retain
\[
 c_0+\left[\frac{(K-c_0(K+M_s-1))_+^2}
 {2(K+M_s-1)(K+M_s)}\right]_B.
\]
Let $c$ be the maximum of these quantities and $c_0$.
If $c>p$, exclude the rectangle.

\item Put $X_B=[\tau(1-e)]_B$.  If $X_B\le q$, return no
exclusion.  For $1\le k\le G-3$ form
\[
 u_k=\min\left\{1,\left[\frac{(X_B-q)\gamma_k}{q}\right]_B\right\}.
\]
Keep only the first occurrence of each strict increase, stopping
when $u_k=1$.  If there is no increase, return no exclusion.

\item Define the rounded, nonincreasing allowances
\begin{equation}\label{eq:lower-rounded-allowance}
 \alpha_J=\min\left\{p,
 \max_{\substack{s:\ A_{s,J}>v_+\\ M_s>1}}
 \left[\frac{A_{s,J}-v_+}{A_{s,J}-v_++M_s-1}\right]_B\right\}.
\end{equation}
Put $Z_B=[\tau(1-19q/20)]_B$.  If $Z_B\le0$, return no
exclusion.  Let $r_\ell=[Z_Bs_\ell]_B$.  For each retained $k$
with $n_k=m-k-1\ge1$, compute
\[
 h_k=\max_{1\le\ell\le n_k}
 \min\{r_\ell,\alpha_{k+\ell+1}\}.
\]
The first argument increases with $\ell$ and the second decreases,
so only their crossing is needed.  More explicitly, let $\ell_*$ be the
largest index in $\{1,\ldots,n_k\}$ with
$r_{\ell_*}\le\alpha_{k+\ell_*+1}$, or let $\ell_*=0$ if there is none.  Then
\begin{equation}\label{eq:lower-crossing}
 h_k=\begin{cases}
 \alpha_{k+2},&\ell_*=0,\\
 \max\{r_{\ell_*},\alpha_{k+\ell_*+2}\},&0<\ell_*<n_k,\\
 r_{n_k},&\ell_*=n_k.
 \end{cases}
\end{equation}
This crossing may be found by integer bisection with initial
endpoints $0,n_k+1$.

\item Start $I=c$ and $v_{\mathrm{old}}=0$.  In increasing order
of the retained $k$, put $v=(u_k-1/10)_+$ and replace
\[
 I\longleftarrow I+(v-v_{\mathrm{old}})h_k.
\]
If $I>p$, exclude the rectangle.  If $h_k=0$, stop with no
exclusion. Otherwise replace $v_{\mathrm{old}}$ by $v$ and continue.
Stop also when no admissible $\ell$ remains.  If no strict
comparison has succeeded, return no exclusion.
\end{enumerate}
The final sum is compared exactly, without rounding its products.
Omitting an index whose cumulative rank has not increased does not
change the sum.  Once a missed-mass bound vanishes, later ones also
vanish.  A strict excess in a partial sum is sufficient because all
remaining terms are nonnegative.

\subsection{The causal order and the terminal values}

Start with
\[
 A_h=\max\{2,h/2\}\quad(3\le h\le8),
 \qquad p^{\mathrm{old}}=(0,1).
\]
For each $G=9,10,\ldots,179$, in this order, set
\begin{equation}\label{eq:lower-seed}
 \tau=\max\{A_{G-1},G/2\},\qquad p_0=0,\quad p_1=1.
\end{equation}
At radius $i=2,\ldots,\lfloor G/2\rfloor$, first take
\[
 l=\max\{p_i^{\mathrm{old}},\mathcal B(p_{i-2},p_{i-1}),
 \mathcal S_{i-1}(p_{i-1})\},
\]
interpreting a missing old coordinate as zero.  For $i<5$ set $p_i=l$.
For $i\ge5$, put
\begin{equation}\label{eq:lower-trial-window}
 u=\max\{l,\min(\tau-B^{-1},\ l+1/2,\ p_{i-1}+1+1/50)\}.
\end{equation}
Perform at most ten trial steps.  At each step set
$z=[(l+u)/2]_B$ and stop if $z\le l$.  Otherwise apply the preceding
test with $d=i-2$.  On exclusion replace $l$ by $z$. On no exclusion
replace $u$ by $z$.  Then set $p_i=l$.

The upper endpoint in this last search is only a limit on the values
we try to prove.  A failed test asserts no feasibility and contributes
no new lower bound.  Every tested value satisfies $z<\tau$ by
\eqref{eq:lower-trial-window}.  This restriction guarantees the
positive gate mass used in the argument and avoids any use of the
unproved output threshold at its own girth.

After all radii have been computed, put
\begin{equation}\label{eq:lower-terminal}
 t_G=p_{\lfloor G/2\rfloor}+p_{\lfloor(G-1)/2\rfloor},
 \qquad A_G=\max\{\tau,t_G\},
 \qquad p^{\mathrm{old}}=p.
\end{equation}
Require $t_G\ge G-4$ before advancing to the next girth.  The
complementary-ball argument gives, in the original finite graph,
\begin{equation}\label{eq:lower-finite-endpoint}
 n-1\ge rt_G,
\end{equation}
and hence justifies the new anchor $A_G$.  Previous profiles remain
valid at larger girth.  In particular every auxiliary anchor used
above was proved earlier, except that $h_s(J)=G$ uses the fixed
input $\tau$, never $A_G$ or the desired value $G-4$.

\begin{proposition}[Validity of the finite induction]\label{prop:lower-soundness}
Every profile coordinate and anchor produced by the recurrence is a
valid lower bound for the stated class of digraphs.  A successful
test excludes every real pair in its enclosure.
\end{proposition}
\begin{proof}
The unrounded basic and strip comparisons are monotone on their capped
domains. The rounded comparisons preserve order on the storage grid, and every stored division in an accepted branch has
nonnegative numerator and positive denominator. In the harmonic branch $F-x\ge1$ and $F-y\ge1$. For an active strip $K>0$ and $M_s>1$ give $K+M_s-1>0$. Exposure denominators occur only for $q>0$, and the two return reserves contribute only when positive. These conditions justify rounding the retained quotients down.  The ordinary
update subtracts a ceiling, so it too rounds in the required
direction.  On the storage grid the rounded return-time updates are nondecreasing. At every step their rounded values are bounded by the corresponding unrounded updates at the true inputs. Induction therefore gives the prescribed lower bounds.  Each rounded allowance $\alpha_J$ decreases weakly in $J$ because the available anchor decreases and $K/(K+M_s-1)$ increases in $K>0$ for $M_s>1$. Downward rounding, a maximum over the same widths, and a cap at $p$ preserve this order. Thus, as the first return time $k$ increases, each admissible second-time choice yields a weakly smaller minimum and the set of choices only shrinks. The computed missed-mass bounds in the summation by parts are consequently nonincreasing.
Consequently \eqref{eq:lower-parts} justifies rounded cumulative
ranks, and the nonnegative rank increments justify rounded
allowances.  A rounded harmonic value in the mixed estimate is
valid by \eqref{eq:lower-interpolation}.

The enclosing bisections use only necessary lower-growth
inequalities.  Thus all actual pairs under the failed-target
assumption remain in their final rectangle.  Every rejection is
one of \eqref{eq:lower-empty}, \eqref{eq:lower-shifted},
\eqref{eq:lower-direct}, $c>p$, or the strict reverse of
\eqref{eq:lower-incidence-test}.  Each has just been proved
impossible for an actual pair.  The uniform-twin argument converts
these strict closed-ball exclusions to positive-ball lower bounds
in the original graph. A positive ball strictly below its proposed
bound leaves room for a sufficiently small root atom.  Exact
equality of a proposed profile bound requires no exclusion.

Induct first on the radius at fixed $G$, and then on $G$.  At a
radius step only smaller-radius bounds, the already valid old
profile, and established anchors are read.  After its completion,
\eqref{eq:lower-finite-endpoint} proves the new anchor.  This is
precisely the order \eqref{eq:lower-seed}--\eqref{eq:lower-terminal}.
\end{proof}

As a simple arithmetic example, at $G=9$ one has $F=\tau=9/2$.
From $p_0=0,p_1=1$, the ordinary and harmonic estimates both give
\[
 p_2\ge 1+\frac79=\frac{16}{9}.
\]
The stored coordinate is therefore $p_2=1.777777$.  In integer
units the ordinary calculation is
\[
 10^6+10^6-
 \left\lceil\frac{10^{12}}{4500000}\right\rceil
 =1777777.
\]
Thus the rounding loses less than $10^{-6}$ at this step, and it
loses it on the lower-bound side.  The same convention applies to
every later radius and return estimate.

Table~\ref{tab:terminals} gives four of the terminal values. The recurrence computes every intervening girth in order.
\begin{table}[H]
\centering
\begin{tabular}{@{}rr@{\qquad}rr@{}}
\toprule
 $G$&$t_G$&$G$&$t_G$\\
\midrule
 9&6.539680&60&56.006576\\
 100&96.270967&179&175.717782\\
\bottomrule
\end{tabular}
\caption{Selected lower bounds $t_G$ for $T_G$, with all entries rounded as in the verifier.}\label{tab:terminals}
\end{table}
The calculation contains $171$ consecutive girths, 8,165 profile
coordinates, and 73,100 single-enclosure trial tests.  Its smallest
value of $t_G-(G-4)$ is $0.006576$, at $G=60$. Its final value is
$t_{179}=175.717782$.  Together with
Proposition~\ref{prop:lower-soundness}, these finite rational
comparisons prove \eqref{eq:lower-result}.

To obtain the additive-four bound when $t=n/r\le175$, note first
that positive minimum outdegree guarantees a directed cycle, so the
actual girth $g$ is finite. If $g\le8$, the harmonic bound gives
$t\ge T_g\ge g/2\ge g-4$. If $9\le g\le178$, the computed
anchor at $G=g$ gives $t\ge T_g\ge g-4$. In both cases integrality
yields $g\le\lfloor t\rfloor+4$. Finally, $g\ge179$ would imply
$t\ge T_{179}\ge175.717782>175$, a contradiction.

The computational supplement contains \texttt{low.js}, which computes
the lower profiles using integer arithmetic, the full output in
\texttt{lower-profiles.json}, and the 171 terminal bounds in
\texttt{terminal-bounds.tsv}. From the root of the data repository,
run \texttt{python3 -I verify.py} to recompute both parts of the proof
and compare their outputs with the supplied data. This entry point
uses Python's standard library and Node.js with BigInt support.

\section{Four continuous estimates above 175}\label{sec:policy}

This appendix gives the arithmetic and the analytic extension to an entire
ray for the geometric interfaces of Section~\ref{sec:upper}.  Every decimal
in the tables below denotes the indicated terminating rational number.
In particular, numerical sampling of ranks or ratios is not part of the
argument.  Put
\begin{gather*}
 T=175,\quad A=6,\quad C=4,\quad K=C-1=3,\quad m=2,\quad F=11,\\
 \kappa=\frac{1619}{1000},\quad \epsilon=10^{-5},\quad
 \tau=1-\frac mT,\quad \phi=1+\frac KT.
\end{gather*}
Here $A$ is the allowance for the length of an auxiliary cycle. The choice $A=6$ leaves two units beyond the earlier-cap bound and keeps the coefficient $(A-C_{\mathrm{ord}})(1+1/s)-C$ nonnegative in both repair estimates below. This lets us bound its contribution to every ratio $t\ge T$ by its value at $T$.
Since $\kappa>1$ and $\kappa^2-\kappa-1=2161/10^6>0$, the
golden-ratio exceptional-set estimate of Section~\ref{sec:upper} permits
discarding at most $\kappa e$ of a prefix of mass $z$.

\begin{proposition}\label{prop:policy175}
The four regions in Table~\ref{tab:policy-input} cover all $0\le R\le11$ and $-R\le b\le11$. On each region, the data constructed below give $f=z-\kappa e>0$, $1-f\le\beta<1$ and continuous nonincreasing functions $h_0,h_1:[0,z]\to(0,1)$. With the scores and coefficients defined in this appendix, they satisfy
\begin{align*}
 &\beta q_+ < \Delta_*<q_-,\qquad S_d(\Delta_*)<1,\\
 &0<J_i(u)<1/3,\qquad S_i(h_i(u);s_i)+J_i(u)<1
    &&(0\le u\le z,\ i=0,1),\\
 &V_*/q+\underline{B}_*q+\underline{C}_*>2+U_0/T &&(q_-\le q\le q_+).
\end{align*}
Here $S_d$ is the no-gate score and $J_i$ bounds the return length divided by $t$. The coefficient $V_*$ is as in \eqref{eq:upper-dual}; $\underline{B}_*$ and $\underline{C}_*$ are the rational lower enclosures of the coefficients $B_*$ and $C_*$ defined there. The inequalities apply to every real $t\ge175$. Outside these near regions the far-cut score is at most $724/735$.
\end{proposition}

\subsection{Rational parameters and normalized scores}

Use $L_0\le R\le U_0$, $b_0\le b\le b_1$ for a region. This avoids
confusing $L_0$ with the least failing integer cap.  The rational input is
Table~\ref{tab:policy-input}.  Both repair depths are $s_0=s_1=5$.
The no-gate depth is $s_d=3$ in every row.  The column $\omega$ is the
interpolation fraction used to select $\beta$ below.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}c cc ccc cc cc@{}}
\toprule
Region & $[L_0,U_0]$ & $[b_0,b_1]$ & $z$ & $e$ & $\omega$
 & $H_{c,0}$ & $\theta_0$ & $H_{c,1}$ & $\theta_1$\\
\midrule
1 & $[0,7/8]$ & $[-7/8,2]$ & $0.56$ & $0.066$ & $0.6$
  & $0.88$ & $0.85$ & $0.89$ & $0.65$\\
2 & $[0,7/8]$ & $[2,11]$ & $0.56$ & $0.048$ & $0.6$
  & $0.878$ & $0.95$ & $0.88$ & $0.75$\\
3 & $[7/8,11]$ & $[-11,2]$ & $0.8$ & $0.136$ & $0.6$
  & $0.848$ & $0.75$ & $0.88$ & $0.75$\\
4 & $[7/8,11]$ & $[2,11]$ & $0.84$ & $0.064$ & $0.8$
  & $0.9$ & $0.75$ & $0.88$ & $0.75$\\
\bottomrule
\end{tabular}
\caption{The four-region parameters, with exact rational entries.
The fixed repair depths are $s_0=s_1=5$ and $s_d=3$.}
\label{tab:policy-input}
\end{table}

Define the uniform bounds
\begin{align*}
 q_+&=1+\frac{\max(0,-b_0)}T,&
 q_-&=1-\frac{\max(0,b_1)}T,&
 P_*&=1+\frac{U_0+b_1}T,\\
 C_{\mathrm{ord}}&=\frac{q_-+(1-U_0/T)/2}{\phi},&
 X&=\tau(K+L_0),&Y&=\tau\bigl(K+eT+(1-e)b_0\bigr),\\
 f&=z-\kappa e,&a_-&=q_-(1-f),& \rho&=\frac{q_+}{X-q_+}.
\end{align*}
These are the bounds used in Section~\ref{sec:upper}. The geometric variables satisfy $q_-\le q\le q_+$ and
$p+q\le2+R/t\le2+U_0/T$.  Here $C_{\mathrm{ord}}$ is the lower order credit supplied
by the preceding half balls.  The checks below include $q_->0$, $P_*\ge1$,
$X>q_+$, $Y>0$, and $0<f<z\le1$. The constant $a_-$ is a
uniform lower bound for the actual cutoff $a=q(1-f)$ in
Section~\ref{sec:upper}; it need not equal that cutoff.

For $\ell_s=1+1/s$, define the endpoint repair score
\begin{equation}\label{eq:policy-score}
 S_i(h;s)=\ell_s\left[\frac12+
 \frac{(s+P_*-1)h+\phi\lambda_i}
 {T(1-h)+K(2-h)}\right]
 +\frac{(A-C_{\mathrm{ord}})\ell_s-C}{T},
 \qquad \lambda_i=i\beta q_+,\quad i=0,1.
\end{equation}
For level zero the exposure is zero.  Level one applies to every actual
exposure threshold in $[q(1-f),\beta q]$. The light mass is at most
$\max(0,h-a_-)$ and its exposure numerator is at most $\lambda_1$.
These are precisely the two directions needed in the graph-to-score
estimate.  The no-gate score has numerator $(s_d+P_*)\Delta_*$ and equals
\[
 S_d(\Delta_*)=\ell_{s_d}\left[\frac12+
 \frac{(s_d+P_*)\Delta_*}{T(1-\Delta_*)+K(2-\Delta_*)}\right]
 +\frac{(A-C_{\mathrm{ord}})\ell_{s_d}-C}{T}.
\]
In particular, the extra $1$ in this numerator is retained.
Set
\begin{align*}
 E_d&=\frac{1-((A-C_{\mathrm{ord}})\ell_{s_d}-C)/T}{\ell_{s_d}}-\frac12,\\
 \Delta_*&=\min\left\{\frac{998}{1000},\,
 \frac{E_d(T+2K)}{s_d+P_*+(T+K)E_d}-\frac1{50000}\right\},\\
 \beta&=1-f+\omega\left(\frac{\Delta_*}{q_+}-(1-f)\right).
\end{align*}
Direct rational comparison gives $0<\Delta_*<q_-<1$ when $b_1>0$,
$\Delta_*>a_-$, $1-f\le\beta<\Delta_*/q_+$, and $S_d(\Delta_*)<1$.
All four rows have $b_1>0$.

\subsection{Clocks, inverse allowances, and their derivatives}

For $x\ge0$ write $v=x/(2+x)$ and define rational functions
\begin{equation}\label{eq:policy-log}
 L_{32}(x)=2\sum_{k=0}^{31}\frac{v^{2k+1}}{2k+1},\qquad
 U_{32}(x)=L_{32}(x)+\frac{2v^{65}}{65(1-v^2)}.
\end{equation}
The positive series for $2\operatorname{arctanh}v$ and its geometric
tail imply
$L_{32}(x)\le\log(1+x)\le U_{32}(x)$, including $x=0$.
This displays the entire logarithm error bound used below.

For each $i\in\{0,1\}$ let
\begin{align*}
 M_i&=\max(0,H_{c,i}-ia_-),&u_i&=\kappa e+\theta_i f,\\
 \sigma_i&=\frac{\tau\rho}{1+\rho u_i},&
 j_i&=\frac3T+\tau U_{32}(\rho u_i)-\sigma_i u_i
       +\tau U_{32}\left(\frac{M_i}{Y-M_i}\right),\\
 J_i(u)&=j_i+\sigma_i u.&&
\end{align*}
In every row $M_i<Y$.  The geometric return bound is
\[
 J_{i,\mathrm{true}}(u)\le\frac3T+
 \tau\log(1+\rho u)-\tau\log(1-M_i/Y).
\]
Concavity of $\log(1+\rho u)$ makes its tangent at $u_i$ an
upper bound on the \emph{whole} interval $0\le u\le z$.
Consequently $J_{i,\mathrm{true}}\le J_i$ on that whole interval,
even if $u_i$ lies outside a subsequently retained portion.
The exact checks give $0<j_i<J_i(z)<1/3$.

Put $\ell=6/5$ and, for each level, define
\begin{align*}
 H&=1-\ell/2-((A-C_{\mathrm{ord}})\ell-C)/T,& E_i(u)&=H-J_i(u),\\
 \alpha&=T+2K,&\gamma&=T+K,\\
 B&=\ell(s_i+P_*-1),&d_i&=\ell\phi\lambda_i,\\
 N_i(u)&=\gamma E_i(u)+B,&
 v_i(u)&=\frac{\alpha E_i(u)-d_i}{N_i(u)}.
\end{align*}
The continuous allowance is
\begin{equation}\label{eq:policy-allowance}
 h_i(u)=\min\{H_{c,i},v_i(u)-\epsilon\},\qquad 0\le u\le z.
\end{equation}
The checks $E_i(z)>0$, $N_i(z)>0$, $v_i(z)>\epsilon$,
$B>0$, and $d_i\ge0$ imply positivity throughout this interval.
The derivative is
\[
 v_i'(u)=-\frac{\sigma_i(\gamma d_i+\alpha B)}{N_i(u)^2}<0.
\]
Thus $h_i$ is continuous, positive, nonincreasing, and less than one.
It consists of at most a constant piece followed by one decreasing
linear-fractional piece.  Moreover
$\max(0,h_i(u)-ia_-)\le M_i$, so the ceiling used in its clock is
valid without a circular assumption on the allowance.

The derivative with respect to $h$ of the fraction in
\eqref{eq:policy-score} is
\[
 \frac{(s_i+P_*-1)(T+2K)+(T+K)\phi\lambda_i}
 {[T(1-h)+K(2-h)]^2}>0.
\]
Solving $S_i(h;s_i)+J_i(u)=1$ gives exactly $h=v_i(u)$.
Subtracting $\epsilon$ and then taking the minimum proves
\begin{equation}\label{eq:policy-pointwise}
 S_i(h_i(u);s_i)+J_i(u)<1\qquad(0\le u\le z).
\end{equation}
This proves all ranks at once. Endpoint evaluations in the checker are
additional consistency checks, not the argument for intermediate ranks.

\subsection{Exact integrals and the incidence surplus}

The crossing of the two pieces in \eqref{eq:policy-allowance} is the
clipping to $[0,z]$ of
\[
 u_{*,i}=\frac{H-j_i-
     ((H_{c,i}+\epsilon)B+d_i)/
       (\alpha-\gamma(H_{c,i}+\epsilon))}{\sigma_i}.
\]
Its denominator $\alpha-\gamma(H_{c,i}+\epsilon)$ is positive
in all eight cases.  Let $Q_i=d_i+\alpha B/\gamma>0$.
On an inverse piece $[u_-,u_+]$ the exact integral is
\begin{equation}\label{eq:policy-integral}
 \int_{u_-}^{u_+} h_i(u)\,du=
 (\alpha/\gamma-\epsilon)(u_+-u_-)
 -\frac{Q_i}{\gamma\sigma_i}
       \log\frac{N_i(u_-)}{N_i(u_+)}.
\end{equation}
Indeed $v_i-\epsilon=\alpha/\gamma-\epsilon-Q_i/N_i$
and $N_i'=-\gamma\sigma_i$.  Add $H_{c,i}$ times the length of
any flat piece in the tail $[\kappa e,z]$.  Replace the positive logarithm
in \eqref{eq:policy-integral} by
$U_{32}((N_i(u_-)-N_i(u_+))/N_i(u_+))$, and divide by $f$.
Call the resulting rational lower average $\underline H_i$.
The minus sign before the logarithm is why its \emph{upper} enclosure
is required here.  Both lower averages are positive.

For the integrated incidence inequality retain $V_*$ and define rational lower enclosures of $B_*$ and $C_*$:
\begin{align*}
 V_*&=\frac{\Delta_*^2}{2(1-\beta)},\\
 \underline{B}_*&=2-f+\frac{\beta^2}{2(1-\beta)}
      +fL_{32}\left(\frac f{1-\beta}-1\right)
      -\frac{\beta f}{1-\beta},\\
 \underline{C}_*&=\underline H_0+
       \left(\frac f{1-\beta}-1\right)\underline H_1
       -\frac{\Delta_*\beta}{1-\beta}.
\end{align*}
Here the argument of $L_{32}$ and both allowance coefficients are
nonnegative because $\beta\ge1-f$.  A lower logarithm enclosure is
therefore correct in $\underline{B}_*$. Together with $\underline H_i\le H_i$, this gives $\underline{B}_*\le B_*$ and $\underline{C}_*\le C_*$ in the notation of \eqref{eq:upper-dual}. Since $q>0$, replacing the two coefficients by these enclosures weakens its lower bound. Convexity of $V_*/q+\underline{B}_*q$ gives
\begin{equation}\label{eq:policy-dual}
 \frac{V_*}{q}+\underline{B}_*q+\underline{C}_*\ \ge\
 \frac{V_*}{q_-}+\underline{B}_*q_-+\underline{C}_*+
 \min\left\{0,(q_+-q_-)\left(\underline{B}_*-\frac{V_*}{q_-^2}\right)\right\}
 \ >\ 2+\frac{U_0}T.
\end{equation}
The first inequality is its tangent at $q_-$, minimized over
$q\in[q_-,q_+]$.  Each of the two tangent endpoint values increases
with $\underline{B}_*$, so taking the lower logarithm enclosure remains valid after
this minimum.  This keeps the same actual $q$ in the coupled terms.
The incidence lower bound of Section~\ref{sec:upper} now contradicts
$p+q\le2+U_0/T$.

\begin{table}[htbp]
\centering
\begin{tabular}{@{}c rr@{}}
\toprule
Region & Incidence surplus $\times10^9$ & Clock slack $\times10^9$\\
\midrule
1 & $>1\,664\,472$ & $>103\,434$\\
2 & $>20\,678\,794$ & $>40\,121$\\
3 & $>12\,582\,949$ & $>128\,707$\\
4 & $>237\,373\,713$ & $>325\,132$\\
\bottomrule
\end{tabular}
\caption{Exact rational lower bounds on $10^9$ times each quantity.
The incidence surplus is the
right-hand tangent bound in \eqref{eq:policy-dual} minus $2+U_0/T$.
The clock slack is $\min_i(1/3-J_i(z))$.}
\label{tab:policy-margins}
\end{table}

\subsection{Why the endpoint controls the whole ray}

We give the finite-to-ray step explicitly.  Keep all policy choices,
including $\Delta_*,\beta,h_i$, fixed at their $T$ values.  For $t\ge T$ let
$\tau_t=1-m/t$ and $\phi_t=1+K/t$.  The bounds $q_-,q_+,P_*$
remain conservative, while the half-ball credit is at least $C_{\mathrm{ord}}$.
For $0<h<1$, $t(1-h)+K(2-h)$ increases with $t$, and
$\phi_t\lambda_i$ decreases.  The additive repair offsets decrease
because
\[
 (A-C_{\mathrm{ord}})\ell_{s_d}-C\ge0,\qquad (A-C_{\mathrm{ord}})\ell_{s_i}-C\ge0,
\]
as checked rationally in every row.  Hence both repair scores are bounded
above by their endpoint versions.

The rank-clock monotonicity is slightly less immediate.  Fix $Z=K+L_0$,
$q_+$, and $0\le u\le1$.  For $w=\tau_t Z/q_+>1$ its clock term is
\[
 G(\tau_t)=\tau_t\log\left(1+\frac{q_+u}{\tau_t Z-q_+}\right).
\]
If $y=u/(w-1)$, differentiation gives
\[
 G'(\tau_t)=\log(1+y)-\frac{wu}{(w-1)(w-1+u)}
 \le y-\frac{w}{w-1+u}y\le0.
\]
The last inequality uses $u\le1$.  Since $\tau_t$ increases, this term
decreases.  For the light term let $W_t=K+et+(1-e)b_0>0$.
It is $-\tau_t\log(1-M_i/(\tau_t W_t))$.
For fixed $W_t$ and $v=M_i/(\tau_t W_t)<1$, its derivative in
$\tau_t$ is $-\log(1-v)-v/(1-v)\le0$. Its derivative in $W_t$
is also nonpositive.  Both $\tau_t$ and $W_t$ increase.
Together with decreasing $3/t$, these facts prove the endpoint clock
majorants on the entire ray.  They also preserve the first-stop condition
\[
 (2K-1)t>2Km+K,
\]
whose two sides at $T$ are $875$ and $15$.
Finally $2+U_0/t\le2+U_0/T$, so the same strict incidence surplus works.

For the far region use $s=3$ alone.  The geometric bound, including the
half-root allowance, is
\[
 x_{\mathrm{far}}\le\frac t2+\frac12+\frac{3t+11}{14}.
\]
Consequently its normalized cycle budget satisfies
\begin{equation}\label{eq:policy-far}
 \frac{\ell_3(x_{\mathrm{far}}+6)-4}{t}
 \le\frac{20}{21}+\frac{40}{7t}
 \le\frac{724}{735}=1-\frac{11}{735}<1.
\end{equation}
Thus the far slack is at least $11/735$. The coefficient of
$1/t$ is positive.  This also explains analytically why checking a finite
endpoint suffices for the far branch.

\subsection{The auxiliary allowance and the verification files}

Appendix~\ref{sec:arithmetic} establishes $E(k)$ through $k=175$.
The allowance $A=6$ then uses the least-failure argument of
Section~\ref{sec:upper}: for a repaired graph, first bound its ratio
by $x\ge0$ and prove
\[
 \ell_s(x+6)+J_{\mathrm{ret}}<t+4,\qquad J_{\mathrm{ret}}\ge0.
\]
As shown in \eqref{eq:upper-safe-budget}--\eqref{eq:upper-auxiliary},
this makes the repaired ratio small enough to invoke an earlier integer
cap, with the strict margin absorbing the root and rational-approximation
errors. No universal additive-six theorem is assumed.
Lemma~\ref{lem:induced-cap} separately supplies $m=2$ for subsets of
the original graph.

The fixed input and exact standard-library verifier are, respectively,
\begin{verbatim}
certificate-A6-golden-four175.json
check_continuous_golden.py
\end{verbatim}
The verifier denotes $\Delta_*$, $P_*$, $C_{\mathrm{ord}}$, and $V_*$ by
\texttt{D}, \texttt{P}, \texttt{credit}, and \texttt{V}, respectively.
It uses rational arithmetic, with precisely
\eqref{eq:policy-log} for every logarithm.  It checks region coverage,
positive denominators, signed offsets, the no-gate test, both whole-prefix
inverse tests, and the strict integrated margins in
Table~\ref{tab:policy-margins}.  The following command checks the supplied parameters directly.
\begin{verbatim}
python3 -I check_continuous_golden.py \
  certificate-A6-golden-four175.json
\end{verbatim}
From the root of the data repository, the command \texttt{python3 -I verify.py} runs both the finite induction and this upper check. The executable verifies scalar comparisons. The graph hypotheses are the
separate arguments in Section~\ref{sec:upper}.  The derivative and integral
arguments above provide the explicit bridge from these rational checks
to every rank and every real ratio $t\ge175$.


\begin{thebibliography}{9}
\bibitem{ABCGZ}
R.~Aharoni, E.~Berger, M.~Chudnovsky, H.~Guo and S.~Zerbib,
Nonuniform degrees and rainbow versions of the Caccetta--H\"aggkvist conjecture,
\emph{SIAM J. Discrete Math.} \textbf{37} (2023), 1704--1714.
\href{https://doi.org/10.1137/22M1529658}{doi:10.1137/22M1529658}. \href{https://arxiv.org/abs/2110.11183v3}{arXiv:2110.11183v3}.
\bibitem{AGKS}
H.~Arendacz, A.~Grzesik, P.~Kuc and W.~Sikora,
Every digraph with minimum out-degree \(r\) has a directed cycle of length at most \(n/r+2.5\),
\href{https://hexagonmath.org/abs/2612.04042v1}{Hexagon 2612.04042v1} (2026).
\bibitem{CH}
L.~Caccetta and R.~H\"aggkvist,
On minimal digraphs with given girth,
in \emph{Proceedings of the Ninth Southeastern Conference on Combinatorics, Graph Theory, and Computing}, Congressus Numerantium \textbf{21} (1978), 181--187.
\bibitem{CS}
V.~Chv\'atal and E.~Szemer\'edi,
Short cycles in directed graphs,
\emph{J. Combin. Theory Ser. B} \textbf{35} (1983), 323--327.
\href{https://doi.org/10.1016/0095-8956(83)90059-X}{doi:10.1016/0095-8956(83)90059-X}.
\bibitem{Hamidoune}
Y.~O.~Hamidoune, A note on minimal directed graphs with given girth,
\emph{J. Combin. Theory Ser. B} \textbf{43} (1987), 343--348.
\href{https://doi.org/10.1016/0095-8956(87)90009-8}{doi:10.1016/0095-8956(87)90009-8}.
\bibitem{HoangReed}
C.~T.~Ho\`ang and B.~Reed, A note on short cycles in digraphs,
\emph{Discrete Math.} \textbf{66} (1987), 103--107.
\href{https://doi.org/10.1016/0012-365X(87)90122-1}{doi:10.1016/0012-365X(87)90122-1}.
\bibitem{Nishimura}
T.~Nishimura, Short cycles in digraphs,
\emph{Discrete Math.} \textbf{72} (1988), 295--298.
\href{https://doi.org/10.1016/0012-365X(88)90219-1}{doi:10.1016/0012-365X(88)90219-1}.
\bibitem{Shen2000}
J.~Shen, On the girth of digraphs,
\emph{Discrete Math.} \textbf{211} (2000), 167--181.
\href{https://doi.org/10.1016/S0012-365X(99)00323-4}{doi:10.1016/S0012-365X(99)00323-4}.
\bibitem{Shen}
J.~Shen, On the Caccetta--H\"aggkvist conjecture,
\emph{Graphs Combin.} \textbf{18} (2002), 645--654.
\href{https://doi.org/10.1007/s003730200048}{doi:10.1007/s003730200048}.
\bibitem{Sullivan}
B.~D.~Sullivan, A summary of problems and results related to the Caccetta--H\"aggkvist conjecture, AIM Preprint 2006-13 (2006).
\href{https://arxiv.org/abs/math/0605646}{arXiv:math/0605646}.
\end{thebibliography}
\end{document}